\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz,booktabs}
\definecolor{sea}{RGB}{0,97,110}
\definecolor{rust}{RGB}{163,64,13}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Matthew J. Katz},pdftitle={Ball Traces, Diameter, and Exact Distance Oracles for Disk Graphs}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Ot}{\widetilde O}
\newcommand{\Os}{O^*}
\newcommand{\cell}{\operatorname{cell}}
\newcommand{\ecc}{\operatorname{ecc}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\parity}{\mathbb F_2}
\newcommand{\crs}{\operatorname{cr}}
\title{Ball Traces, Diameter, and Exact Distance Oracles\\ for Disk Graphs}
\author{Matthew J. Katz\\[2pt]
  \small The Stein Faculty of Computer and Information Science\\[-1pt]
  \small Ben-Gurion University of the Negev, Beer Sheva, Israel\\[-1pt]
  \small\href{mailto:matya@bgu.ac.il}{\texttt{matya@bgu.ac.il}}}
\date{}
\begin{document}
\makeatletter
\begingroup
\centering
{\LARGE \@title\par}
\vspace{.7em}
{\large \@author\par}
\endgroup
\makeatother
\begin{abstract}
Given $n$ closed disks in the plane, we compute the exact diameter
of their intersection graph and the distance from each vertex to a
farthest vertex. The expected time is $\Ot(n^{9/5})$ for unit disks
and $O(n^{11/6+\varepsilon})$ for arbitrary radii, for any fixed
$\varepsilon>0$. Within these bounds we also construct exact distance
oracles with worst-case query times $O(\log^2(2n))$ and $O(\log(2n))$,
respectively. For unit disks we can reduce the query time to
$O(\log(2n))$ using $O(n^{9/5+\varepsilon})$ space and the same
bound on expected preprocessing time.

How many different subsets of $r$ fixed vertices can we reach
from a vertex $v$ in at most $k$ hops, as $v$ and $k$ vary?
We prove a tight worst-case bound of $\Theta(r^3)$, even when
the fixed vertices form a clique in a unit disk graph. The upper
bound allows a fixed offset at each of the $r$ vertices and
extends to pseudo-disks and a larger class of Jordan regions.

The cubic bound lets us order the targets of many searches so that
short lists of intervals describe the targets reached from each
source. For unit disks we use the extension to Jordan regions to
order the targets within each group of nearby sources. The same
order works for all four parts of each source disk cut by two
perpendicular lines. For arbitrary radii
we develop a data structure for disks carrying intervals of colors.
In logarithmic time we can decide whether a query disk meets, for
each color, at least one disk carrying that color.
\end{abstract}

\section{Introduction}
Let $G=(V,E)$ be the intersection graph of $n$ closed disks in the
plane. Each disk is a vertex, and two distinct vertices are adjacent
if their disks intersect. Let $d(s,t)$ be the number of edges on a
shortest path from $s$ to $t$, or infinity if there is no such path.
The \emph{eccentricity} of $s$ is the distance to a farthest vertex,
$\ecc(s)=\max_{t\in V}d(s,t)$. The diameter is the largest eccentricity.

A breadth-first search (BFS) from a single vertex takes $O(n\log n)$
time given the disks~\cite[full version, Theorem 9]{bfs}, even when
the graph has quadratically many edges. Repeating the search from all
$n$ sources takes $O(n^2\log n)$ time. How can we share work among
these searches when each source may have a different farthest vertex?

\paragraph{Previous work and results.}
We write $\Ot$ to suppress polylogarithmic factors and $\Os$ to allow
an additional factor $n^\varepsilon$ for any fixed $\varepsilon>0$.
For a structure on $m$ points the analogous factor is $m^\varepsilon$.
Chan et al.~\cite{chan} gave the first truly subquadratic
algorithm for exact diameter in unit disk graphs, with expected
time $\Os(n^{2-1/18})$. For disks of arbitrary radii, Das et
al.~\cite{das} compute all eccentricities deterministically in
$\Ot(n^{2-1/104})$ time. Using farthest-color Voronoi diagrams,
Bae et al.~\cite{bae} obtain expected diameter bounds of
$\Ot(n^{23/12})$ for unit disks and $\Ot(n^{31/16})$ for arbitrary
disks. Gudmundsson and Wong~\cite{gw} give an independent algorithm
for arbitrary disks that computes all eccentricities in expected
$\Os(n^{47/24})$ time.

Our diameter algorithms return exact answers. Their
random choices affect only the running time. We use the real RAM
model with constant-time operations on algebraic objects of constant
complexity.

\begin{theorem}\label{thm:main}
Given $n$ closed disks of arbitrary radii in the plane, one can
compute all eccentricities and the diameter of their intersection
graph exactly in expected $\Os(n^{11/6})$ time.
\end{theorem}

\begin{theorem}\label{thm:oracle}
For the same input one can construct an exact distance oracle in
expected $\Os(n^{11/6})$ time. Its space is $\Ot(n^{11/6})$ and
its deterministic worst-case query time is $O(\log(2n))$.
\end{theorem}

\begin{theorem}\label{thm:unit}
Given $n$ unit disks in the plane, one can compute all eccentricities
and the diameter of their intersection graph exactly in expected
$\Ot(n^{9/5})$ time. Within this time one can build an exact distance
oracle of $\Ot(n^{9/5})$ space with $O(\log^2(2n))$ worst-case query
time. For any fixed $\varepsilon>0$, one can instead obtain
$O_\varepsilon(\log(2n))$ worst-case query time with
$O_\varepsilon(n^{9/5+\varepsilon})$ space and the same bound on
expected preprocessing time.
\end{theorem}

For comparison, Bae et al.~\cite[Theorem 21]{bae} obtain
polylogarithmic query time with expected construction time and
space $\Ot(n^{2-1/20})$ for unit disks and $\Ot(n^{2-1/24})$
for arbitrary disks.

\subsection*{How the searches share work}
The \emph{graph ball} $B_j(s)=\{t:d(s,t)\le j\}$ is the closed
$j$-hop neighborhood of $s$ for $j\ge0$. For $j<0$ it is empty.
Imagine a matrix with one row for each ball and one column for
each target $t$. Entry $((s,j),t)$ is one if $d(s,t)\le j$.
We want the first round in which each target appears at each
source, without writing down the whole matrix.

\paragraph{Ordering the targets.}
The row $001111001110$ takes two intervals, $[3,6]$ and $[9,11]$.
Putting its ones first would reduce this to one interval. We
need a single order that works well for many rows, so we try to
put similar columns next to each other.

Following Chan et al.~\cite{chan}, compare columns on a random
sample of rows. A larger sample makes agreement more informative
but can create more classes. How many can $r$ rows $(s_i,j_i)$
distinguish? Column $t$ selects the set $\{i:d(t,s_i)\le j_i\}$.
We call this set a \emph{trace}. More generally, add a common integer
$k$ to all $j_i$ and let both $t$ and $k$ vary. This lets us start
the searches at different times by choosing a shift $k(t)$ for
each column. For this general family, the bound of four on generalized
distance VC-dimension~\cite[Theorem 2.9]{chan} gives $O(r^4)$ distinct
traces. We prove a tight bound of $\Theta(r^3)$ in the worst case.

\emph{Why cubic?} Draw a shortest path from each center $t$ to
each site $s_i$ it selects, joining consecutive disk centers by segments.
If two centers each select a site missed by the other, the
corresponding paths cannot cross. A crossing would let us
exchange their tails and reach at least one of the missed sites
within its allowance. On four sites this observation gives a parity
identity. Applying the identity to overlapping quadruples lets us
span the indicators of all traces by just $O(r^3)$ functions.

For $M$ rows and at most $n$ columns, sampling about $n^{1/3}$
rows gives an order with $\Ot(Mn^{2/3})$ intervals in expectation.
For $M=\Theta(n)$ this is tight up to logarithmic factors,
even for a single shifted round with all sources in a clique (Section~\ref{sec:clique}).
To turn this bound into a fast algorithm, we need to compute
many unions of intervals cheaply.

\paragraph{Computing a round.}
For $j\ge1$ the next row of a source is the union of the current
rows of its neighbors and itself.
\[
 B_j(s)=\bigcup_{v\in N[s]}B_{j-1}(v),\qquad N[s]=B_1(s).
\]
We use rows to compute these unions and columns to store the
results. By symmetry, a column at round $j$ lists the sources
reached by a search from its target.

\paragraph{Sharing columns.}
Following Chan et al.~\cite{chan} and Bae et al.~\cite{bae}, we
partition the graph into pieces of diameter at most $b$. We first
describe the algorithm for arbitrary radii, with $b=\lceil n^{1/6}\rceil$.
If a target is 100 hops from the representative of a piece of
diameter three, it reaches every vertex of the piece between rounds
97 and 103. Starting its search 100 rounds early puts all seven
rounds in $[-3,3]$. The same shift by the appropriate distance
works for every target, however far away.

Within a piece, the set of vertices reached by a search is its
\emph{state}. Searches in the same state share the work of expanding
it inside the piece. They can diverge when a search starts or a
path enters from outside. Distances from boundary vertices tell
us when to account for these arrivals. Even for a new state, the
cubic bound helps us find an earlier one to copy with few changes.

\paragraph{Which rounds matter?}
We group nearby sources within a piece. Small groups can answer
one column at a time. For a large group, run BFS from one member.
If a target reaches this member in round $l$, it reaches every
member within $O(\log n)$ rounds of $l$, by the diameter bound
we ensure for the group. Earlier the entire output column is empty,
and later it is full. Thus each target needs geometric processing
in only $O(\log n)$ rounds per group, even though the piece has
$2b+1$ rounds.

\paragraph{Why sort twice?}
We need short lists of intervals both before and after the update,
although we do not yet know the output rows. We compute about $b$
of them by BFS and sort by their bits. We break ties using about
$n^{1/3}$ input rows. This larger sample is cheap because we already
store the input columns in trees that let us find their first
differing bit. This gives a smaller upper bound for the number
of input intervals than for the number of output intervals.

\paragraph{Why can we afford more output intervals?}
Split the ordered positions into blocks of size $b$.
Regard the positions of one block
as colors. An input disk carries the colors of the targets already
in its row. A source acquires the whole block through its neighbors
if the disks it meets collectively carry every color. For instance,
if the source disk meets two disks carrying $[1,3]$ and $[3,5]$,
it acquires all five positions.
If the answer on a block is neither empty nor full, bisect it
and search both halves. Every split exposes a block containing
an output change. This way the factor of about $b$ needed for
preprocessing is paid only on input intervals. The two costs
balance since $b\,n^{5/3}$ is of order $n^{11/6}$.

This is a rainbow intersection query~\cite{bae}. Consecutive
colors let us build an efficient structure even for queries
chosen adaptively (Theorem~\ref{thm:interval}).

\paragraph{What changes for unit disks?}
We can afford larger pieces, with diameter bound
$b=\lceil n^{1/5}\rceil$, if we can lower the cost of processing
an input interval. Group sources whose centers lie in a small
square. Two perpendicular lines through the center of one source
divide every disk in the group into four parts. For each part,
the coverage test reduces to comparing one coordinate of the
source center with a function of the other. This reduces the cost
per input interval to $\Ot(\sqrt b)$.

The four lists may be long even if their union is short. We need
one order that controls all four at once. The clipped disks can
share entire boundary segments. Our extension of the cubic bound
to Jordan regions (Theorem~\ref{thm:pseudo}) covers this situation
and lets us count the input and output patterns together.

The following comparison omits rounding and polylogarithmic
factors. For arbitrary radii the interval cost also allows a
factor $b^\varepsilon$. Both interval counts are expectations
summed over the large groups and all rounds.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & Arbitrary radii & Unit disks\\
\midrule
Piece diameter bound and block size $b$ & $n^{1/6}$ & $n^{1/5}$\\
Sampled output rows per large group & $n^{1/6}$ & $n^{1/5}$\\
Sampled input rows per large group & $n^{1/3}$ & $n^{1/3}$\\
Input intervals & $n^{5/3}$ & $n^{5/3}$\\
Cost per input interval in partial rows & $b$ & $\sqrt b$\\
Output intervals & $n^{11/6}$ & $n^{9/5}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reading off the answers.}
To recover one distance, find the first round in which the source
belongs to the target's state and undo the shift. To find all
eccentricities, look instead at the last round in which the source
is absent. A state gives a lower bound on the distance for every
source it omits, with equality in that last round. We can therefore
keep the largest bound at each shared state and pass these maxima
to the omitted sources through the trees representing the states.

\paragraph{Guide to the proofs.}
Section~\ref{sec:trace} states both trace bounds and proves the
disk case. Readers interested primarily in the algorithms can
proceed from the two statements to Sections~\ref{sec:algorithm}--\ref{sec:oracle}
for arbitrary radii and then to Section~\ref{sec:unit} for unit
disks. Section~\ref{sec:rainbow} proves the interval-color result,
and Section~\ref{sec:pseudo} proves the bound for Jordan regions.

\section{Cubic bounds on traces of graph balls}\label{sec:trace}
Let $G$ be a connected disk graph. Fix $r$ sites $a_1,\ldots,a_r$
in $V(G)$ with integer weights $w_1,\ldots,w_r$. A vertex $v$ and
an integer $k$ select the sites $i$ for which $d(v,a_i)-w_i\le k$.
We call the selected set a trace. The family of all such traces is
\[
 \F=\big\{\{i:d(v,a_i)\le k+w_i\}:v\in V(G),\ k\in\mathbb Z\big\}.
\]
We count subsets of $[r]=\{1,\ldots,r\}$, so sites may repeat.
Taking $a_i=s_i$, $w_i=j_i$ and $k=0$ recovers the sampled
columns of the introduction. Taking every $w_i=0$ gives the traces
of ordinary graph balls.
\begin{theorem}\label{main}
For every list of $r\ge1$ weighted sites in a connected disk graph,
\[
                |\F|\le 1+r+\binom r2+\binom r3+\binom{r-1}3 .
\]
The order of growth is tight even for unit disk graphs in which the
sites form a clique and all weights are zero.
\end{theorem}

The unit disk algorithm will cut disks into parts whose boundaries
can share entire segments. The following extension lets us treat
these parts as vertices of an auxiliary intersection graph.
A \emph{closed Jordan region} consists of a simple closed curve
and its bounded complementary component. Contact at a single point
counts as intersection. Containment and repeated labeled copies
are allowed.

\begin{theorem}\label{thm:pseudo}
Let $G$ be the connected intersection graph of a finite family of
closed Jordan regions in the plane. Suppose that whenever $D$ and
$E$ intersect and neither contains the other, at least one of
$D\setminus E$ and $E\setminus D$ is path connected.
Then the same bound as in Theorem~\ref{main} holds for every list
of $r\ge1$ sites with integer weights. Its order of growth is tight.
\end{theorem}

This includes pseudo-disks, whose distinct boundaries meet in at
most two points. We defer the proof to Section~\ref{sec:pseudo}.
For disks the geometry is simpler, and the counting argument
developed here will serve both proofs.

\paragraph{How can we count traces using polynomials?}
Write each distinct trace as a row $x$ of $r$ bits. Thus a column
in the introduction becomes a row in this proof. Let $X_i(x)$ be
the bit in position $i$. We work over the two-element field
$\parity$, where $1+1=0$.

For example, on four sites the product $X_1(1+X_2)X_3(1+X_4)$
picks out the row $1010$. It is one on that row and zero on every
other row. In the same way, each trace has its own indicator.
These indicators are linearly independent. If we can express
them all as linear combinations of $d$ functions, there can be
at most $d$ traces.

Expanding the indicators gives products of the $X_i$ with no
repeated factor. There are only $1+r+\binom r2+\binom r3$ such
products of degree at most three. How can we handle the others?

\paragraph{Where geometry enters.}
Draw an edge from each row to each site it selects. On four sites,
compare two rows that select complementary pairs, say $13$ and
$24$. Counting intersections with vertical rays gives a parity
relation between the rows.
We derive this relation in Sections~\ref{sec:drawing}--\ref{sec:four}.
From then on we can forget the drawing.

Theorem~\ref{thm:rows} proves the bound for any family of rows
satisfying this condition with consistent choices of the bits.
Here the ray counts provide those bits, linking the quadruples. On any five sites,
at least one of the ten pairs cannot occur as the exact set selected
among those five. On four sites all six
pairs may occur. Even then, one extra function for each quadruple
containing a fixed site will suffice. This accounts
for the term $\binom{r-1}3$ in the bound.

\subsection{Drawing the incidences}\label{sec:drawing}
The incidence graph has one vertex per row $x$ and one per site $i$,
with an edge $xi$ if $i\in x$. Two rows may have many sites in common.
Call two edges \emph{opposed} if each joins its row to a site
missed by the other row. Only opposed edges need to be disjoint.

\begin{lemma}\label{drawing}
The incidence graph admits a drawing in the plane in
which edges $xi$ and $yj$ are disjoint whenever $i\in x\setminus y$
and $j\in y\setminus x$.
\end{lemma}
\begin{proof}
The contradiction will come from a gap of two hops. Exchanging
the destinations of opposed paths must cost at least two hops
in total, whereas a geometric crossing costs at most one.

We may assume distinct centers with no three collinear. Indeed, enlarge
all radii by the same sufficiently small positive amount, keeping
all disjoint pairs disjoint. Now every intersection has positive slack,
so a sufficiently small generic perturbation of the centers preserves
the graph. In particular, a path of length zero can meet another path
only at a shared graph vertex.

For each row $x$, fix a vertex $v_x$ and an integer $k_x$ realizing
it, so $i\in x$ exactly when $d(v_x,a_i)\le k_x+w_i$. Draw $xi$
along a shortest
path from $v_x$ to $a_i$, joining consecutive disk centers by segments.
Suppose $i\in x\setminus y$ and $j\in y\setminus x$. If the paths
for $xi$ and $yj$ meet, exchanging their tails costs at most one
extra edge in total. That is,
\[
 d(v_x,a_j)+d(v_y,a_i)\le d(v_x,a_i)+d(v_y,a_j)+1.
\]
If the paths share a vertex, exchange their suffixes there.
Otherwise two segments $AB$ and $CD$, oriented toward the sites,
cross at a point $p$. We need to connect $A$ to $D$ and $C$ to $B$.

Write $r_A$ for the radius of the disk at $A$, and similarly for the
other endpoints. By the triangle inequality,
\[
 |AC|+|BD|\le |Ap|+|Cp|+|Bp|+|Dp|
 =|AB|+|CD|\le r_A+r_B+r_C+r_D .
\]
Consequently at least one of $AC,BD$ is a graph edge. Interchanging
$C$ and $D$ shows that at least one of the two required connections
$AD,CB$ is an edge. The other takes at most two hops. For instance,
if $CB$ is missing, we can use $CA,AB$ or $CD,DB$. Thus two edges
suffice for one connection and one for the other.

Yet each missed site exceeds its threshold by at least one, since
distances and thresholds are integers. The two site weights enter
the sum once each, regardless of the pairing. Hence
\[
 d(v_x,a_j)+d(v_y,a_i)
 \ge (k_x+w_j+1)+(k_y+w_i+1)
 \ge d(v_x,a_i)+d(v_y,a_j)+2.
\]
This contradiction proves disjointness. To separate incidence
vertices drawn at the same center, move each to a nearby distinct
point and adjust the ends of its incident paths. A path of length
zero becomes a short segment. The finitely many disjoint pairs have
positive clearance by compactness, so sufficiently small changes
preserve all required separations.
\end{proof}

\subsection{Counting crossings with vertical rays}\label{sec:parity}
Our goal is to express the crossing parity of two paths using
only counts taken at their endpoints. The key observation is that when we add crossing counts
along a path, the contributions at its internal vertices cancel.
We prove the identity also for paths that cross, since we will
need that case in Section~\ref{sec:pseudo}.

Consider polygonal walks $P$ from $s$ to $t$ and $Q$ from $u$ to
$v$. We allow a walk to be closed. Assume that vertices of one walk
do not lie on the other, that crossings are transverse, and that
distinct vertices have distinct horizontal coordinates. We can ensure these conditions simultaneously for all opposed
edges by small perturbations and a generic choice of axes.
Discard any zero-length segments. Count crossings with multiplicity,
one per crossing pair of segments. All counts in this argument are
taken modulo two.

Write $U_P(z)$ and $D_P(z)$ for the parities of the numbers of
segments of $P$ hit by the upward and downward vertical rays from
$z$, respectively. We use these counts only when $z$ is a vertex
of the other walk, so a ray cannot hit a bend of $P$.

\paragraph{Two segments.}
Take a segment $AB$ of $P$ and a segment $CD$ of $Q$. We claim that
\[
 \crs(AB,CD)=D_{AB}(C)+D_{AB}(D)+U_{CD}(A)+U_{CD}(B).
\]
If their horizontal projections are disjoint, both sides vanish.
Otherwise consider the interval of overlap. At each end of the
interval, exactly one segment has an endpoint. The ray from that
endpoint contributes one precisely when $AB$ lies below $CD$
there, whichever segment supplies the endpoint. The two contributions
differ precisely when the segments exchange vertical order, that is,
when they cross (Figure~\ref{fig:rays}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.85cm,font=\small]
\foreach \shift/\k in {0/0,5.4/1,10.8/2}{
\begin{scope}[xshift=\shift cm]
\fill[black!6] (1,-.42) rectangle (3,2.35);
\ifnum\k=0
\draw[very thick,sea] (0,1.3) node[left] {$A$} -- (3,1.3) node[right] {$B$};
\draw[very thick,rust] (1,.56) node[left] {$C$} -- (4,.56) node[right] {$D$};
\draw[dashed,->] (1,.56)--(1,-.25);
\draw[dashed,->] (3,1.3)--(3,2.23);
\node at (2,-.92) {No hits};
\else
\draw[very thick,sea] (0,.56) node[left] {$A$} -- (3,.56) node[right] {$B$};
\ifnum\k=1
\draw[very thick,rust] (1,1.6) node[left] {$C$} -- (4,1.6) node[right] {$D$};
\draw[dashed,->] (3,.56)--(3,2.23);
\node at (2,-.92) {Two hits};
\else
\draw[very thick,rust] (1,1.6) node[left] {$C$} -- (3.8,-.66) node[right] {$D$};
\draw[dashed,->] (3,.56)--(3,2.23);
\node at (2,-.92) {One hit};
\fi
\draw[dashed,->] (1,1.6)--(1,-.25);
\fi
\end{scope}}
\end{tikzpicture}
\caption{The shaded strip is the common horizontal range of the two
segments. Only the rays at its ends can contribute. Exactly one hits
the opposite segment when the segments cross.}\label{fig:rays}
\end{figure}

\paragraph{Two walks.}
Sum the identity over all segment pairs. Each internal vertex
contributes twice, once for each incident segment of its walk.
Consequently
\[
 \crs(P,Q)=D_P(u)+D_P(v)+U_Q(s)+U_Q(t).
\]
In particular, two closed walks cross evenly.

To use upward rays throughout, let $[a<b]$ be one if $a$ lies to
the left of $b$, and zero otherwise. The vertical line through $z$
meets $AB$ with parity $[A<z]+[B<z]$. Summing along $P$ again
cancels the internal vertices, giving
$D_P(z)+U_P(z)=[s<z]+[t<z]$. Substitution yields
\begin{equation}\label{eq:par1}
 \crs(P,Q)=U_P(u)+U_P(v)+U_Q(s)+U_Q(t)
             +[s<u]+[s<v]+[t<u]+[t<v].
\end{equation}

\subsection{One function for each quadruple}\label{sec:four}
Choose the drawing in general position, with no nonincident
vertex on an edge and all vertex abscissas distinct. Order the sites
from left to right, relabeling them if necessary. We use $xi$ for
the walk drawing that edge. For $i\in x$ and $j\notin x$, let
$\lambda_{xi}(j)=U_{xi}(j)$.

Suppose a row $x$ selects sites $1,3$ and misses $2,4$.
There are two edges and two missed sites, giving the sum
\[
 \lambda_{x1}(2)+\lambda_{x1}(4)+\lambda_{x3}(2)+\lambda_{x3}(4).
\]
In general, for a quadruple $Q$, define a function on the rows by
\begin{equation}\label{eq:Y}
 Y_Q(x)=
 \begin{cases}
 \displaystyle\sum_{i\in x\cap Q,\ j\in Q\setminus x}\lambda_{xi}(j)
       &\text{if }|x\cap Q|=2,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
Why sum these four terms? Suppose rows $x,y$ select complementary
pairs $A,B$ within $Q$. For $i\in A$ and $j\in B$, the edges
$xi,yj$ are opposed, so Lemma~\ref{drawing} gives $\crs(xi,yj)=0$.
Applying~\eqref{eq:par1} and isolating the two site terms gives
\[
 \lambda_{xi}(j)+\lambda_{yj}(i)
 = U_{xi}(y)+U_{yj}(x)+[x<y]+[x<j]+[i<y]+[i<j].
\]
Now sum over $A\times B$. Every term on the right that depends on
only one of $i,j$ occurs twice, and $[x<y]$ occurs four times.
Only the comparisons between sites remain. Thus
\begin{equation}\label{eq:par2}
 Y_Q(x)+Y_Q(y)=\#\{(i,j)\in A\times B:i<j\}\pmod 2.
\end{equation}
Number the sites of $Q$ from $1$ to $4$ in increasing order.
For $12\mid34$ all four comparisons hold. For $13\mid24$ the only
failed comparison is $3<2$, and for $14\mid23$ exactly two comparisons hold.
Interchanging $A$ and $B$ replaces each count by four minus that
count. Hence only the split $13\mid24$ gives odd parity.

\subsection{A counting theorem for binary rows}\label{sec:span}
We now discard the drawing. For each row we retain the selected
sites and one bit $\lambda_{xi}(j)$ for each selected $i$ and
missed $j$. The essential point is that the same bit is used in
every quadruple in which this pair contributes.

\begin{theorem}[Counting rows]\label{thm:rows}
Let $\F$ be a family of distinct subsets of $[r]$, where $r\ge1$.
For each row $x\in\F$ and each $i\in x$, $j\notin x$, suppose
we can assign a bit $\lambda_{xi}(j)$, the same for every
quadruple containing $i$ and $j$. Define $Y_Q$ by~\eqref{eq:Y}.

For every quadruple $Q$, number its sites $1,2,3,4$ in increasing
order. Suppose that whenever $x\cap Q$ and $y\cap Q$ form
complementary pairs, the sum $Y_Q(x)+Y_Q(y)$ in $\parity$ is
one for the split $13\mid24$ and zero for $12\mid34$ and
$14\mid23$. Then
\[
             |\F|\le 1+r+\binom r2+\binom r3+\binom{r-1}3 .
\]
\end{theorem}

For disks, the upward ray counts satisfy these hypotheses
by~\eqref{eq:par2}. Thus Theorem~\ref{thm:rows} will give the upper
bound in Theorem~\ref{main}. In Section~\ref{sec:pseudo} we will
correct the ray counts to account for crossings of opposed edges.

\paragraph{How different quadruples are linked.}
Fix five sites and a row $x$. In computing the five values of
$Y_Q(x)$, we use the same bit each time a selected site $i$ and
a missed site $j$ contribute. We claim that each such bit occurs
an even number of times.

\begin{lemma}\label{lem:five}
For any set $L$ of five sites, $\displaystyle\sum_{Q\subset L,\ |Q|=4}Y_Q=0$.
\end{lemma}
\begin{proof}
Fix a row $x$. If it selects fewer than two sites of $L$ or misses
fewer than two, every summand is zero. Suppose it selects exactly two.
Each contributing quadruple contains both selected sites and two of
the three missed sites. For any selected $i$ and missed $j$, the term
$\lambda_{xi}(j)$ occurs twice, once for each choice of the other
missed site. The two copies cancel. If $x$ selects three sites, the
same count holds, now choosing the other selected site.
\end{proof}

\paragraph{What happens on four sites?}
Recall the indicator of $1010$. Its expansion contains $X_1X_2X_3X_4$,
as does the expansion of every other pattern indicator on these
sites. Over $\parity$, a sum of such indicators retains the product
of all four bits exactly when the number of indicators is odd.
The parity condition gives us just such a sum.

\begin{lemma}\label{lem:quartic}
Write $X_J=\prod_{i\in J}X_i$, with $X_\varnothing=1$.
Suppose that for each two-element subset $A$ of a quadruple $Q$
there is a row $x$ with $x\cap Q=A$. Then $Y_Q$ is equal on all
rows to $X_Q$ plus a polynomial of degree at most three in the
bits of $Q$.
\end{lemma}
\begin{proof}
For each pair $A\subset Q$, fix a row selecting $Q\setminus A$
within $Q$. The parity condition then forces the same value $t_A$
of $Y_Q$ on every row selecting $A$ within $Q$. Sum the condition
over the three splits. Each pair occurs once, and only the split
$13\mid24$ contributes one. Thus
$\sum_{A\subset Q,\,|A|=2}t_A=1$.

The indicator of the pattern $A$ is one precisely when all sites in
$A$ are selected and all other sites in $Q$ are missed. Hence
\[
 Y_Q=\sum_{\substack{A\subset Q\\|A|=2}}
 t_A\prod_{i\in A}X_i\prod_{j\in Q\setminus A}(1+X_j).
\]
Each indicator has coefficient one on $X_Q$. Thus the coefficient of
$X_Q$ in the sum is one, as claimed.
\end{proof}

\paragraph{Why some pair is missing on five sites.}
Let $L$ consist of five sites. Suppose that for each of its ten
pairs $A$ there is a row $x_A$ with $x_A\cap L=A$.
Sum Lemma~\ref{lem:five} over these ten rows. Since $Y_Q(x_A)=0$
unless $A\subset Q$, interchanging the sums gives
\[
 0=\sum_{\substack{A\subset L\\ |A|=2}}
       \sum_{\substack{Q\subset L\\ |Q|=4}}Y_Q(x_A)
  =\sum_{\substack{Q\subset L\\ |Q|=4}}
       \sum_{\substack{A\subset Q\\ |A|=2}}Y_Q(x_A).
\]
For each $Q$ the six terms in the inner sum come in three
complementary pairs. Their contributions are $0,1,0$, as in
Lemma~\ref{lem:quartic}. The five quadruples therefore contribute
one in total, a contradiction. Thus on any five sites at least
one pair is missing.

\begin{proof}[Proof of Theorem~\ref{thm:rows}]
Fix a site $a$. Let $W$ be the span, over $\parity$, of the
following two families of functions on the rows.
\[
 \underbrace{X_J\quad (|J|\le3)}_{\text{monomials of degree at most three}}
 \qquad\text{and}\qquad
 \underbrace{Y_Q\quad (|Q|=4,\ a\in Q)}_{\text{quadruples containing }a}.
\]
In fact $W$ contains every $Y_Q$. If $a\notin Q$, apply
Lemma~\ref{lem:five} to $Q\cup\{a\}$ to obtain
\[
             Y_Q=\sum_{i\in Q}Y_{(Q\setminus\{i\})\cup\{a\}} .
\]
Each term on the right belongs to our list, whether or not all
six pairs occur on its quadruple.

We show that $W$ contains every monomial $X_J$. The idea is to
look at a smallest counterexample. Minimality forces all patterns
on $J$ to occur. Five sites are then impossible, and on four sites
the parity condition supplies the missing monomial.

Suppose, then, that $J$ has minimum size with $X_J\notin W$.

\emph{Every pattern on $J$ must occur.}
Indeed, if no row selects exactly $A$ within $J$, the indicator
of that pattern vanishes on all rows.
\[
              0=X_A\prod_{i\in J\setminus A}(1+X_i).
\]
The expansion contains $X_J$ exactly once. Every other term is
indexed by a proper subset of $J$ and hence belongs to $W$ by
minimality. This would put $X_J$ in $W$ as well.

Thus every subset of $J$ occurs as $x\cap J$ for some row $x$.
In the usual terminology, the rows \emph{shatter} $J$. If $J$
contained five sites, the rows would realize all ten pairs on
those sites, which we have just ruled out. Also,
$|J|\ge4$ since all smaller monomials are in our list.

It follows that $|J|=4$ and all six pairs occur on $J$.
By Lemma~\ref{lem:quartic}, $X_J$ is the sum of $Y_J$ and a
polynomial of degree at most three. Both belong to $W$, again a
contradiction.

Finally, each row indicator expands into monomials and hence lies
in $W$. The $|\F|$ indicators are linearly independent, whereas
our list contains only $\sum_{j=0}^3\binom rj+\binom{r-1}3$
functions. This proves the bound.
\end{proof}

\paragraph{Formal verification.}
The accompanying file \texttt{DiskRays.lean} contains a Lean~4
proof of Theorem~\ref{thm:rows}. For Euclidean disks it also
derives the upper bound from explicit assumptions on hop distances,
disk adjacency, and pairs of segments. For disjoint segments it uses
their vertical order over the common horizontal range. For meeting
segments it uses distance additivity through a meeting point and
the triangle inequality. The formal proof does not cover the realization of these
assumptions in the Euclidean plane, the Jordan-region extension,
or the algorithms.

\subsection{Tightness, even inside a clique}\label{sec:clique}
\paragraph{A first example.}
A square can select three prefixes independently, one on each
of three rays. This already gives a cubic number of traces.

\medskip
\noindent\begin{minipage}[c]{.57\linewidth}
Take the integer grid in $[-20m,20m]^2$, realized by disks of
radius $1/2$. In coordinates $u=x+y$, $v=x-y$, graph distance
becomes $\ell_\infty$ distance. Put $s_i=4(m+i)$ for $1\le i\le m$
and take the sites $(-s_i,0),(s_i,0),(0,s_i)$. The square
\[
 [-s_i,s_j]\times[s_k-s_i-s_j,s_k]
\]
selects the first $i,j,k$ sites on the respective rays, since its
bottom lies below the horizontal axis. Its center has even
coordinates and its radius is integral, so it represents a graph
ball. The $m^3$ choices give distinct traces.
\end{minipage}\hfill
\begin{minipage}[c]{.41\linewidth}\centering
\begin{tikzpicture}[x=.254cm,y=.254cm,font=\footnotesize]
\fill[sea!7] (-7,-6) rectangle (8,9);
\draw[->,gray] (-11,0)--(11,0) node[right] {$u$};
\draw[->,gray] (0,-6.8)--(0,11) node[above] {$v$};
\draw[sea,thick] (-7,-6) rectangle (8,9);
\foreach \x in {6,...,10}{
 \foreach \i/\j/\k in {-\x/0/7,\x/0/8,0/\x/9}{
 \ifnum\x>\k
 \draw[draw=rust,fill=white,thick] (\i,\j) circle[radius=1.8pt];
 \else
 \fill[sea] (\i,\j) circle[radius=1.9pt];
 \fi}}
\node[above left] at (-7,0) {$-s_i$};
\node[above right] at (8,0) {$s_j$};
\node[above right] at (0,9) {$s_k$};
\node[below] at (.5,-6) {$s_k-s_i-s_j$};
\end{tikzpicture}
\par\small For $m=5$ the square selects two, three and four sites.
\end{minipage}\par\medskip

Can we still make three independent choices when all the sites
are adjacent? The next construction does so. It also shows why
even the best target order may require many intervals.

\paragraph{What we want to realize.}
Scale the disks to radius $1/2$, so adjacency means center distance
at most one. For every $m\ge1$ we construct a unit disk graph with
$2m$ sites $a_1,\ldots,a_m,c_1,\ldots,c_m$ in a single square of
side $1/2$. For every $1\le i\le l\le m$ and $1\le k\le m$, a ball
of radius $2k$ will select precisely
\begin{equation}\label{eq:intervalprefix}
            \{a_i,\ldots,a_l\}\ \cup\ \{c_1,\ldots,c_k\}.
\end{equation}
Thus an interval and a prefix can be chosen independently, giving
$m\binom{m+1}{2}$ distinct traces.

\paragraph{How the two choices are made.}
Arrange the vertices in layers numbered $0,\ldots,2m$. Put the sites
in layer zero. Each layer $j$ contains two lists
$A_j=(a_1^j,\ldots,a_m^j)$ and $C_j=(c_1^j,\ldots,c_m^j)$, where
$a_i^0=a_i$ and $c_q^0=c_q$. Layer $j=2k>0$ also contains one
target $t_{i,l}^j$ for each interval $[i,l]$.

No edge skips a layer. A path of at most $j$ hops from a site to
layer $j$ must therefore advance one layer at every step.
It suffices to specify edges between consecutive layers.
We orient them forward for the description. Edges within a layer
can never help a path meet this hop limit.
\begin{enumerate}
\item From $A_{j-1}$ to $A_j$ and from $C_{j-1}$ to $C_j$ the
edges match equal indices. There are no edges from $A_{j-1}$ to $C_j$.
\item From $C_{j-1}$, precisely the first $\lfloor j/2\rfloor$
vertices have edges to $A_j$, each to every vertex of $A_j$.
\item The predecessors of $t_{i,l}^{2k}$ are the vertices with
indices $i,\ldots,l$ in $A_{2k-1}$ and the first $k$ vertices
of $C_{2k-1}$. Targets have no forward edges.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=.43cm,font=\small]
\foreach \j in {0,1,2,3}{
 \node at (\j,9.65) {layer $\j$};
 \foreach \q in {1,2,3,4}{
  \ifnum\j<3
   \draw[black!30] (\j,\q)--(\j+1,\q);
   \draw[black!30] (\j,\q+4.75)--(\j+1,\q+4.75);
  \fi
 }
}
\node at (4.3,9.65) {layer $4$};
\foreach \q in {1,2,3,4}{
 \node[left] at (-.06,\q) {$a_{\q}$};
 \node[left] at (-.06,\q+4.75) {$c_{\q}$};
}
\foreach \q in {2,3}{\draw[sea,very thick] (0,\q)--(3,\q)--(4.3,4.9);}
\foreach \q in {1,2}{\draw[rust,very thick] (0,\q+4.75)--(3,\q+4.75)--(4.3,4.9);}
\foreach \j in {0,1,2,3}{
 \foreach \q in {1,2,3,4}{
  \fill[black!45] (\j,\q) circle (2pt);
  \fill[black!45] (\j,\q+4.75) circle (2pt);
 }
 \foreach \q in {2,3}{\fill[sea] (\j,\q) circle (2.45pt);}
 \foreach \q in {1,2}{\fill[rust] (\j,\q+4.75) circle (2.45pt);}
}
\fill (4.3,4.9) circle (2.6pt) node[right] {$t_{2,3}^4$};
\end{tikzpicture}
\caption{The four selected sites for $m=4$, $k=2$ and $[i,l]=[2,3]$.
The diagram shows the matchings and the last step to the target.
Edges from $C$ to $A$ are omitted. They cannot bring any additional
site to this target in four steps.}
\label{fig:tracks}
\end{figure}

These rules imply~\eqref{eq:intervalprefix}. A path starting at
$a_p$ must keep index $p$ until the last step. A path from $c_q$
can follow its matching and go directly to the target on the last
step if $q\le k$. If $q>k$, even a detour through an $A$-list is
impossible, since the first layer in which $c_q$ can enter such a
list is $2q>2k$. See Figure~\ref{fig:tracks}.

\paragraph{Realizing the forward edges.}
Each $A$-list is a vertical column, one unit to the right of
the preceding one. The $C$-lists move one unit in a slightly
downward direction. To keep each matching exact, we place each
list perpendicular to its direction of motion. The tilt brings
one more $C$-index within reach of the next $A$-list every two
layers. Fix $m$ and take
$\varepsilon>0$ sufficiently small. Put
\[
 h=\varepsilon^2,\qquad
 v=(\sqrt{1-\varepsilon^2},-\varepsilon),\qquad
 w=(\varepsilon,\sqrt{1-\varepsilon^2}).
\]
Use the following centers, identifying vertices with their centers.
\begin{align*}
 a_p^j&=(j,ph),\\
 c_q^j&=(1/25,7/25)+jv+(2q-3/2)\varepsilon w,\\
 t_{i,l}^j&=\left(j-\frac{(l-i+1)^2h^2}{8},\frac{(i+l)h}{2}\right)
                  \qquad (j=2,4,\ldots,2m).
\end{align*}
All sites fit strictly inside a square of side $1/2$. All
$x$-coordinates in layer $j$ lie between $j-1/10$ and $j+1/10$,
so no edge skips a layer. The $A$-matching follows from the unit
horizontal displacement. The $C$-matching follows because $v,w$
are orthogonal unit vectors. From $A_{j-1}$ to $C_j$ the horizontal
displacement tends to $26/25>1$. A target in layer $j$ lies strictly
to the left of $x=j$. In the next layer, if present, the $A$-list
lies on $x=j+1$ and the $C$-list lies strictly to its right for
small enough $\varepsilon$. Thus no target has a forward edge.

The two scales separate the choices. The tilt changes squared
distances from the $C$-lists by order $\varepsilon$, whereas the vertical
separation of a target from a point in the preceding $A$-list
contributes only $O_m(h^2)$ to the squared distance. This is why the horizontal
setback of a target is proportional to $h^2$.

For the remaining edges from $C_{j-1}$, let $p$ be any vertex
of $A_j$ or any target in layer $j$. In either case
$p=(j,0)+O_m(\varepsilon^2)$. The choice of $1/25$ and $7/25$
makes the limiting distance exactly one, since $24^2+7^2=25^2$.
Expanding gives
\[
 \|p-c_q^{j-1}\|^2
 =1+\frac{14}{25}(2q-j-1/2)\varepsilon+O_m(\varepsilon^2).
\]
The coefficient never vanishes. It is negative precisely when
$q\le\lfloor j/2\rfloor$, as required.

Finally, write $L=l-i+1$. The target is centered vertically on
the chosen interval and set back just enough to reach both ends.
Indeed,
\[
 \|t_{i,l}^j-a_p^{j-1}\|^2
 =1+h^2\left(\left(p-\frac{i+l}{2}\right)^2-\frac{L^2}{4}\right)
       +\frac{L^4h^4}{64}.
\]
The absolute displacement in index is at most $(L-1)/2$ inside
the interval and at least $(L+1)/2$ outside. Thus the squared
distance is at most one exactly for $i\le p\le l$. All tests hold
simultaneously for sufficiently small $\varepsilon$, since $m$ is
fixed. This completes the construction. For odd $r\ge3$,
take $m=\lfloor r/2\rfloor$ and add one more site very close to
$a_1$, after the small contraction described below. It can be made
a copy of $a_1$ with the same neighbors outside the pair. The
original traces remain distinct when restricted to the first $2m$
sites.

\paragraph{A lower bound for every target order.}
One choice of distance thresholds works simultaneously for all these
targets. Take $z=c_1$. For every target $t=t_{i,l}^{2k}$ we have
$d(z,t)=2k$, since $c_1$ is always selected and no edge skips a
layer. Thus the matrix with entries
\[
                  {\bf 1}\{d(s,t)\le d(z,t)\}
\]
already contains all the traces in~\eqref{eq:intervalprefix} as
columns, with sites $s$ indexing the rows.

Replace each site by $m^2$ copies. We can keep the centers distinct
by first contracting all coordinates slightly to make every edge
strict, and then perturbing the copies within the resulting slack.
Copies of a site form a clique and have identical neighbors
outside it. Projecting a path back to the original graph and lifting
an original path to any chosen copies show that distances to targets
are unchanged. Use any copy of $c_1$ as $z$.
The graph has $n=\Theta(m^3)$ vertices, including $\Theta(m^3)$
targets. Any two target columns differ on all copies of at least
one site. In every target order, therefore, the sum of Hamming
distances between consecutive columns is $\Omega(m^5)$. Each run
of ones accounts for at most two changes in its row. Hence every
order requires $\Omega(n^{5/3})$ intervals in total. Inserting the
other vertices into the order cannot decrease this count.

This example concerns a single round, $j=0$, with the offsets used in
Section~\ref{sec:algorithm}. It shows that the interval bound of
Section~\ref{sec:orders} for $\Theta(n)$ rows is tight up to
logarithmic factors. It gives no lower bound on the time needed
to compute the diameter.

\section{Growing many graph balls in a piece}\label{sec:algorithm}
We first describe the searches as if we could afford to visit
every target in every round. We will see where this is affordable
and how to skip rounds elsewhere. Assume that $G$ is connected
and $n\ge2$. We handle disconnected graphs in Section~\ref{sec:oracle}.

\subsection{Putting all searches on the same clock}

\paragraph{Pieces and boundary distances.}
Set $b=\lceil n^{1/6}\rceil$. A vertex is a \emph{boundary vertex}
if it has a neighbor outside its piece. The remaining vertices
are \emph{interior}. We use the following form of the decomposition
of Chan et al.~\cite{chan}, proved for arbitrary disks by
Das et al.~\cite[Lemma 9]{das}. In $\Ot(n^2/b)$ time we can
partition $V$ into connected pieces $P$ of diameter at most $D=b$
in $G[P]$, identify all $\Ot(n/b)$ boundary vertices and compute
their distances to all vertices in $G$. The lemma requires
$48\log_2(n+2)\le b\le n$. This holds for sufficiently large $n$
for both choices of $b$ in this paper. For smaller instances
we can run BFS from every vertex and store all distances.

The distance arrays immediately give the eccentricities of the
boundary vertices. They also tell us when a search that leaves a
piece can return to it. By connectivity, every proper piece has a
boundary vertex, so there are $\Ot(1+n/b)$ pieces. Choose a boundary
vertex $z$ to represent each piece. If $P=V$, choose any $z$ and run
one BFS from it. Unless stated otherwise, all distances are in $G$.

Fix a piece $P$, let $M=|P|$, and write $\partial P$ for its boundary.
For each $t\in V$ set $\omega(t)=d(z,t)$ and start its search in
round $-\omega(t)$. For this piece we keep all $n$ targets.
The \emph{state} at the end of round $j$ is
\[
 X_j(t)=\{s\in P:d(s,t)\le j+\omega(t)\}.
\]
By the triangle inequality the first round containing $s$ satisfies
\begin{equation}\label{eq:oracleclock}
 j=d(s,t)-d(z,t)\in[-b,b],\qquad d(s,t)=j+\omega(t).
\end{equation}
Thus $X_{-b-1}(t)=\varnothing$ and $X_b(t)=P$.
Every state is the trace on $P$ of a ball in $G$. In particular,
the number $p$ of distinct states in this piece satisfies
\begin{equation}\label{eq:states}
 p=O(\min\{M^3,nb\})
\end{equation}
by Theorem~\ref{main} and by counting the pairs $(t,j)$.

\paragraph{Advancing one round.}
Let $H(X)$ be the union of the closed neighborhoods in $G[P]$ of
the vertices of $X$. To advance one round, we need only one
additional list, which we can prepare before the search starts.
\[
 E_j(t)=\{v\in\partial P:d(v,t)-d(z,t)=j\}
          \ \cup\ \{v\in P:v=t,\ j=-d(z,t)\}.
\]
Here the last set contributes the single vertex $t$ if it lies in
$P$ and its search starts in this round. Then
\begin{equation}\label{eq:oraclestep}
             X_j(t)=H(X_{j-1}(t))\cup E_j(t).
\end{equation}
Indeed, a shortest path enters an interior vertex of $P$ from
within $P$, unless it starts there. We supply the first arrival at each boundary vertex explicitly,
even if it could also be inferred from a neighbor in $P$. Conversely, every vertex added by
either rule is at the required distance. This argument allows a
shortest path to leave and reenter $P$.

\subsection{Two decisions about size}
There are two separate questions. Can we store every round for a
piece? How should we advance the search within a round? For the
second question we will group nearby vertices in the piece.
Both decisions use the threshold $b^2$, for different reasons.

\begin{itemize}
\item In a \emph{large piece} ($M\ge b^2$) we can store a pointer to
each $X_j(t)$. There are at most $n/b^2$ such pieces, so this costs
$O((n/b^2)nb)=O(n^2/b)$. We update the interior by groups.
\item In a \emph{small piece} ($M<b^2$) we treat the entire piece
as a single group and skip rounds between boundary events.
The cost of the neighborhood structure in Section~\ref{sec:sparse}
is essentially cubic in the group size. Here $\sum_{M<b^2} M^3\le nb^4$.
\end{itemize}

In a large piece we maintain a separate reached set on the boundary
for each target. Insert each boundary vertex at the round given
by~\eqref{eq:oracleclock}. Sorting the insertions by round takes
$\Ot(n^2/b)$ time in total, since each boundary vertex contributes
one event per target. For an interior source $s$
let $N[s]$ denote its closed neighborhood in $G$, which lies in $P$.
Then~\eqref{eq:oraclestep} gives
\begin{equation}\label{eq:union}
 [s\in X_j(t)]=[N[s]\cap X_{j-1}(t)\ne\varnothing]
                 \ \lor\ [s=t,\ j=-\omega(t)] .
\end{equation}
Brackets denote truth values. A group $(A,B)$ supplies these
answers for $s\in B$ using the input bits on $A$. We need all
neighbors of every $s\in B$ in $A$, and we want each input to be
used by few groups. The next lemma gives both properties.

\subsection{Grouping the vertices by graph distance}\label{sec:arb}
We would like to partition each piece into small-diameter clusters
so that every interior vertex lies in the same cluster as all its
neighbors. This is too much to ask of one partition. If the entire graph is a path forming a single piece, every pair of consecutive
vertices would have to belong to the same cluster. This forces
the entire path into one cluster. Instead, we use several partitions and ask that each
vertex have \emph{one} partition that keeps its neighborhood intact.

\begin{lemma}\label{lem:groups8}
In expected $\Ot(n)$ time we can form groups $(A,B)$ within the
pieces with the following properties.
\begin{enumerate}
\item The sets $B$ partition the interior vertices. If $s\in B$,
then $N[s]\subseteq A$.
\item Each vertex belongs to $O(\log n)$ sets $A$.
\item Any two vertices of $A$ are at graph distance at most
$R=O(\log n)$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use a discrete version of the random shifts of Miller, Peng and
Xu~\cite{mpx}. Fix a piece $P$ and let $d_P$ denote distance in
$G[P]$. Independently for each $v\in P$, draw a nonnegative integer
$\sigma_v$ with $\Pr[\sigma_v\ge i]=2^{-i}$ for integers $i\ge0$.
Assign $u$ to the center $v$ maximizing
\[
                  \sigma_v-d_P(v,u),
\]
breaking ties by a fixed order of the centers. Vertices assigned
to the same center form a cluster. One can think of $v$ as starting a search $\sigma_v$ rounds
early. The first search to reach $u$ wins it. Since $u$ can choose
itself,
$d_P(v,u)\le\sigma_v$ for its winning center $v$.

\paragraph{Keeping a neighborhood together.}
Fix $u$. If the winning score exceeds every other score by at least
three, the same center wins at every neighbor of $u$ in $P$.
Indeed, traversing one edge changes each score by at most one.

To bound the probability of this event, fix a candidate $v$ and
condition on all shifts except $\sigma_v$. Let $t$ be the least
nonnegative integer shift for which $v$ wins at $u$, including
the tie rule. The conditional probability of winning is $2^{-t}$.
At shift $t$ the score already matches or exceeds every competing
score. A shift of at least $t+3$ therefore guarantees a margin of
at least three and has probability $2^{-t}/8$. Averaging and summing over the
mutually exclusive choices of winner gives a probability of at
least $1/8$ that the entire neighborhood lies in one cluster.
For an interior vertex this includes every neighbor in $G$.

\paragraph{Assigning the output rows.}
Perform $L=\lceil 32\log_2(2n)\rceil$ independent partitions in
every piece. Assign each interior vertex to the first cluster
containing its closed neighborhood. For every cluster receiving
an assignment, take $B$ to be the assigned vertices and $A$ the
whole cluster. Thus an input vertex occurs at most $L$ times.

Reject the whole trial if any vertex needing an assignment has
none, or if any shift exceeds $L$. The failure probability is at
most $n(7/8)^L+nL2^{-L}$ by a union bound, hence less than $1/2$.
The probability calculation uses the original, unbounded shifts.
We may abort the entire trial on the first draw exceeding the cap,
since that trial would be rejected in any event. On success the
diameter bound holds with $R=2L$, via the winning center. Including
extra vertices in $A$ is harmless since the union in~\eqref{eq:union}
tests adjacency to each output vertex.

\paragraph{Computing a partition without enumerating edges.}
Initially each vertex stores its own shift and label. In one step
each vertex keeps the better of its current score and the largest
score in its closed neighborhood minus one, carrying along the
winning label and using the same tie rule. All updates use the
previous step. After $i$ steps this gives the best score and label
among centers within $i$ hops in $G[P]$. Indeed, for any center
at distance $i$ a neighbor on a shortest path transmits its score
or a better one. Conversely, no transmission can exceed the score
given by a shortest path, since each edge costs one.
After $L$ steps more distant centers have negative score and
cannot win.

For one step sort the disks by decreasing score, breaking ties
by the carried labels. Build a balanced tree in this order. At
each node store an additively weighted Voronoi diagram of the disks
below it. A query disk of center $x$ and radius $r$ meets a disk
in the node precisely when the minimum of $\|x-x_v\|-r_v$ there
is at most $r$. Descending to the first intersecting disk thus
finds the best neighbor, allowing the vertex itself. The diagrams
take $\Ot(|P|)$ time in total to build and all descents take
$\Ot(|P|)$ time~\cite[Appendix A.2.1]{bae}. To check assignments,
order the disks by cluster instead. The complement of a cluster
is a prefix and a suffix, each a union of logarithmically many
tree nodes. Testing these nodes detects any neighbor outside the
cluster. Summing over pieces, steps and partitions gives the claim.
\end{proof}

For each group write $m=|A|$. Call it small if $m<b^2$ and large
otherwise. Since $\sum m=\Ot(n)$, the cubes of the small group sizes
sum to $\Ot(nb^4)$ and there are $\Ot(n/b^2)$ large groups.
The distinction will matter in Section~\ref{sec:local}.
We can spend $\Ot(nb)$ per large group, enough for $b$
sampled searches and one scan of all targets per round.

\paragraph{How the pieces fit together.}
The following table summarizes the computation. A state pointer
refers to a shared representation of a whole column. The interval
lists exist only during a single update of a large group.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Where & What we compute & Where it is described\\
\midrule
Small piece & States at events and jumps between them & Section~\ref{sec:jumps}\\
Large piece & State pointers for all targets and rounds & Section~\ref{sec:assemble}\\
\quad Boundary & First arrival from each target & Equation~\eqref{eq:oracleclock}\\
\quad Small group & One answer per distinct input & Section~\ref{sec:sparse}\\
\quad Large group & Unions of rows on the active layers & Section~\ref{sec:local}\\
\bottomrule
\end{tabular}
\end{center}

\section{Sharing sets and ordering columns}\label{sec:orders}
We use the cubic bound in two ways. When sets arrive one by one,
a random sample helps us find an earlier set to copy. When many
columns are available at once, a sample helps us order them.
Both arguments count the different patterns visible on a sample.

\subsection{Representing sets by shared trees}\label{sec:versions}
We need to update a set while retaining earlier versions, and to
compare any two versions without inspecting the labels on which
they agree.

\paragraph{Canonical versions.}
Fix a rooted tree of logarithmic height and bounded degree with one leaf
per label. A subset is represented by a bit at each leaf and, at each
internal node, an identifier for the tuple of child identifiers.
At each node a dictionary maps each distinct tuple to a unique
identifier, using exact comparisons. If an update is later undone,
we recover the original identifier, even if the update created
new tree nodes. Updates copy only the nodes on the path from
the changed leaf to the root, and all earlier versions remain available.
Two subsets on the same tree are equal exactly when their root identifiers
agree. To compare two versions, descend only at unequal nodes. Each visited
unequal node lies on a path to a changed leaf. Thus a single update
costs $\Ot(1)$ time, and listing a symmetric difference of size $f$
takes $\Ot(1+f)$ time. We keep identifiers for the empty and full subsets at
every node. We consider polynomial-length sequences, so all identifiers fit in a word. Constants may depend on $\varepsilon$.

\subsection{Finding an earlier set with few differences}\label{sec:previous}
Suppose we encounter three sets in the following order, written
as bit vectors on the same eight labels.
\[
 X=\mathtt{1100100\textcolor{sea}{0}}\quad\longrightarrow\quad
 Y=\mathtt{00110110}\quad\longrightarrow\quad
 X'=\mathtt{1100100\textcolor{sea}{1}}.
\]
The last two sets differ in all eight bits. To prepare the record
of $X'$ we would prefer to copy the record of $X$ and change just
one bit. We call the earlier set whose record we copy the
\emph{predecessor} of the new set. It need not have arrived
immediately before it.

\paragraph{Choosing a predecessor.}
Let $\mathcal P$ be a fixed family of $p$ sets on $k$ labels
such that on any $r\ge1$ labels there are at most $Cr^3$ distinct
restrictions, for a constant $C$. Assume
$p,k\ge1$. We need no list of its members. Finding the closest
earlier set could be expensive. Instead we look for agreement
on the longest possible prefix of a random ordering of the labels.

Build the balanced input tree of Section~\ref{sec:versions} in a
uniformly random order of the labels. For prefix lengths $1,2,4,\ldots$ up to $k$, adding $k$ itself
if necessary, store the first set seen with
each prefix. The roots of the $O(\log(2k))$ subtrees covering the prefix
supply a tuple of identifiers. This tuple is an exact dictionary key. All lookups together
take polylogarithmic time.

A full match returns the stored answer. On the first occurrence of
$X$, let $P(X)$ be the earlier set found at the longest matching
prefix among these lengths. If there is no match, let $P(X)$ be the
empty set, used only as a starting state. List the edits from $P(X)$
to $X$ by comparing their input trees. After processing $X$, insert
its previously unseen prefix keys.

\paragraph{Bounding the edits.}
For the first occurrences only, we claim
\begin{equation}\label{eq:flips}
 \mathbb E\!\left[\sum_X |X\mathbin{\triangle}P(X)|\right]
       =\Ot(kp^{2/3}).
\end{equation}
Long matches tend to require few edits. Short matches are rare,
since the next longer prefix must be new. We bound the two effects
separately to allow the request order to depend on the permutation.

For a stored length $r<k$, define $D_r$ to be the maximum Hamming
distance between any two members of the \emph{whole family}
$\mathcal P$ agreeing on the first $r$ labels, with $D_r=0$ if
no two distinct sets agree. A pair at distance
$f$ agrees with probability at most $(1-f/k)^r$, by sampling without
replacement. Hence
\[
 \Pr[D_r\ge f]\le\min\{1,p^2 e^{-rf/k}\}\quad(f>0),
 \qquad \mathbb E D_r=O(k\log(2p)/r).
\]
The expectation follows by integrating the tail. Taking the maximum
over all possible sets before seeing any requests lets us use
the same bound for every arrival order, including adaptive ones.

If $r$ is the longest matching length, the prefix at
$r'=\min\{2r,k\}$ is new. Two first occurrences charged to $r$
cannot have the same $r'$-prefix, since the earlier one would have
provided a longer match for the later one. For every permutation
there are therefore at most $\min\{p,C(2r)^3\}$ such charges.
At most two first occurrences have no match even at length one.
Consequently, before taking expectations,
\[
 \sum_X |X\mathbin{\triangle}P(X)|
 \le 2k+\sum_{\substack{r<k\\r\text{ a power of two}}}
                \min\{p,8Cr^3\}\,D_r .
\]
This inequality avoids any independence assumption between the number
of charges and their cost. Taking expectations proves~\eqref{eq:flips},
since the dyadic sum of $\min\{p,r^3\}/r$ is $O(p^{2/3})$.
Below $p^{1/3}$ we sum $r^2$, and above it we sum $p/r$.
By Section~\ref{sec:versions} we pay $\Ot(1)$ per new set and per edit to list the changes.

\paragraph{When the tree order is fixed.}
The labels of a state tree will be grouped by geometric considerations.
We can still use a random permutation for the prefix comparisons.
For every stored prefix length keep at each node an auxiliary
identifier for its subset with leaves outside the prefix set to zero.
Combine child identifiers exactly as for the full set. Apply this
rule also when creating full and empty versions. The auxiliary
identifiers need no auxiliary data themselves. This costs a
logarithmic factor and gives exact prefix keys at the root.

\paragraph{Switching between columns and intervals.}
In a binary matrix with ordered columns, a run is a maximal interval
of ones in one row. From the column roots list the differences
between consecutive columns, adding an empty column at both ends.
The changes are precisely the starts and ends of runs. Conversely,
given the runs, sweep their sorted endpoints and update the column
root, keeping a pointer at each position. Either direction costs
$\Ot(M+w+I)$ for $M$ rows, $w$ columns and $I$ runs.

\subsection{Ordering columns by a sample of rows}
How can we choose the order before computing the matrix? We can afford to compute a few rows by BFS. Sort the columns by their
entries in the first sampled row, break ties by the second row, and
continue in this way. Consecutive columns that separate early in
this process might differ in many rows, but there are few places
where this can happen. Columns that remain tied for a long time
probably differ in very few rows.

Suppose two columns first differ on sample seven. We group such
pairs with all pairs agreeing through sample four but separated
by sample eight. Agreement on the first four samples suggests a small Hamming
distance. Separation by the eighth puts the pair at a boundary
between two of the classes distinguished by those eight samples.
This bounds how many such pairs can be adjacent.

For now all columns belong to one layer. In Section~\ref{sec:local}
we will have to keep several layers separate. The lemma allows this
by sorting within each layer and counting runs separately there.

\begin{lemma}\label{lem:sample}
Consider a binary matrix with $M\ge1$ rows and at most $n$ columns,
partitioned into layers. Suppose that for every choice of $r\ge1$
rows there are $O((r+q)^3)$ distinct column patterns on these rows,
counting identical patterns in different layers separately, for
some $q\ge1$.

Sample $\rho$ rows independently and uniformly with replacement,
where $\rho$ is a power of two. Within each layer sort the columns
lexicographically by their sampled entries in sampling order,
breaking remaining ties arbitrarily. The expected total number of
runs of ones, summed over all rows and counted separately within
each layer, is
\[
 \Ot\big(M(n/\rho+\rho^2+q^3)\big).
\]
\end{lemma}
\begin{proof}
A run starts at the first column of its layer or at a change
from zero to one.
Taking $r=1$ shows that there are $O((1+q)^3)$ nonempty layers,
so their first columns start at most $O(Mq^3)$ runs. To bound the
remaining starts, sum the Hamming distances between consecutive
full columns within layers.

For two columns differing in $f$ rows, the probability of agreeing
on the first $r$ samples is at most $\exp(-rf/M)$. Taking a union bound
over at most $n^2$ pairs and integrating the tail, we see that the
expected maximum distance of any agreeing pair is $O(M\log(2n)/r)$.
Take the maximum to be zero if no such pair exists.

Within a layer, all columns with a given sampled prefix form a
single consecutive block. Repeated samples do not increase the
pattern count. Thus there are at most $O((1+q)^3)$ adjacent pairs
separated by the first row, each contributing at most $M$.
For $r=1,2,4,\ldots,\rho/2$, count adjacent pairs agreeing through
$r$ samples but separated by $2r$. There are $O((2r+q)^3)$ such pairs,
since each such pair straddles a distinct boundary between refined classes.
Even though adjacency depends on the sample, we may multiply this
deterministic bound by the expected maximum over \emph{all} pairs
agreeing through $r$ samples.
Pairs still tied after $\rho$ samples contribute $\Ot(nM/\rho)$.
Finally,
\[
 \sum_{r=1,2,4,\ldots,\rho/2}\frac{(2r+q)^3}{r}
 =O(q^3+\rho^2),
\]
by summing separately for $r\le q$ and $r>q$. For $\rho=1$ the sum
is empty.
\end{proof}

For instance, take rows $(s,j)$ with column bit
$[d(s,t)\le k(t)+j]$ for any fixed function $k:V\to\Z$.
Theorem~\ref{main} supplies the hypothesis with one layer and $q=1$,
using sites $(s,j)$ and parameter $k(t)$. With $\rho\asymp n^{1/3}$
we obtain $\Ot(Mn^{2/3})$ expected runs. For $M=\Theta(n)$ the
construction of Section~\ref{sec:clique} shows this is tight up to
logarithmic factors.

\section{Small groups: computing neighborhoods of shared sets}\label{sec:sparse}
For an input set $X\subseteq A$ we want the subset of $B$ reached
in one step. This is a geometric coverage problem. An output disk
is reached if it meets at least one active input disk. In particular,
a disk meets itself, as required for closed neighborhoods.

\begin{lemma}\label{lem:cover8}
Let $A,B$ be two lists of labeled disks with $1\le |B|\le |A|=m$.
Let $\mathcal X$ be a fixed family of subsets of $A$ with at most
$Cr^3$ distinct restrictions to any $r\ge1$ labels. The family need
not be supplied but must be independent of the random choices of
the structure. Requests from this family may be adaptive.
The structure accepts a root identifier
for $X\in\mathcal X$ in its own input tree and returns a root
identifier in its output tree for
\[
 Q(X)=\{s\in B:s\text{ meets a disk in }X\}.
\]
For $K$ online requests the expected total time, including construction,
is $\Ot(K)+\Os(m^3)$. Both trees support the operations of
Section~\ref{sec:versions}. The caller pays for building input
versions by individual updates.
\end{lemma}

A single insertion can cover every output disk. We therefore want a
way to recognize a large set of covered outputs without visiting its
members. We divide the query points into cells. If an active disk
covers an entire cell, its output is known there. Otherwise we recurse
only with disks whose coverage varies within the cell.

\subsection{A hierarchy in three dimensions}
Represent a query disk of center $(x,y)$ and radius $r$ by the
point $(x,y,r)$. For an input disk $v$ this point is covered if
and only if
\[
        (x-x_v)^2+(y-y_v)^2-(r+r_v)^2\le0 .
\]
Both radii are nonnegative, so squaring preserves the intersection
test.

We write $A_u,B_u$ for the input labels and assigned query points
at a node $u$. The root starts with $A,B$. Fix a sufficiently large
constant $c$.

\paragraph{Preserving closed-disk intersections.}
We need the sign tests only at the finitely many query points.
First subtract a common positive infinitesimal from the left side
of the displayed inequality. This makes every equality a strict
incidence and preserves all strict signs. Then perturb the quadratic
coefficients and query points independently at smaller scales.
This puts the surfaces in general position and keeps query points
off cutting boundaries, even for coincident disks. These changes
apply only to the coverage tests. The graph and the family of possible requests stay fixed. For fixed $c$ the cutting sample has constant size, so the
symbolic signs can be evaluated in constant time. Indeed, after
algebraic sign reduction each predicate has bounded degree and uses
constantly many labels. A fixed hierarchy of infinitesimals ordered
by label and coordinate gives a constant-size leading-term test.

\paragraph{Constructing the cutting.}
At a node with $k$ input labels we partition three-dimensional
space into cells of constant complexity. Each query point lies
in the interior of a unique full-dimensional cell. Its cell's
\emph{conflict list} consists of the labels whose perturbed
boundary surfaces meet this open cell. A $1/c$-cutting guarantees
at most $k/c$ labels on each list. Every other label gives the
same answer to all queries in the cell.

Write $V_k$ for the number of vertices in the arrangement of the
$k$ surfaces. In general position each triple of quadrics contributes
only constantly many vertices, so $V_k=O(k^3)$. By Theorem~5.1(iii) of Agarwal, Ezra and
Sharir~\cite{aes}, a $1/c$-cutting has size bounded by
\[
           \Os\big(c^2+c^3V_k/k^3\big)=\Os(c^3).
\]
Here the arbitrarily small polynomial loss is in $c$. Given
$\eta>0$, fix $c$ large enough that there are at most $c^{3+\eta}$
cells. The theorem
constructs the cutting and its conflict lists in expected $O_c(k)$
time. Stop the recursion when $k$ is bounded by a constant depending
on $c$.

\paragraph{What reaches a child.}
Assign each query point to its cell and discard cells with no queries.
For each retained cell pass the labels on its conflict list to the
child. For every other label the polynomial has constant sign in
the open cell, so one evaluation at an assigned point distinguishes
containment from disjointness. With constantly many cells this takes
$O_c(k+|B_u|)$ time at node $u$, including query assignment and
storage of local indices.
Each child builds a fresh cutting in the whole space and distributes
only its own assigned points. Thus cell descriptions retain constant
complexity. At each node choose an independent random permutation
for the input tree of Section~\ref{sec:previous}.
The output tree follows this hierarchy, with a balanced tree on the
query labels at each terminal node. Its height is $O(\log(2m))$.
At a terminal node precompute the output identifiers for every subset
of its constantly many input disks. This takes linear time in the number
of assigned queries, up to a constant depending on $c$ and logarithms.

\subsection{Processing a request}
At each node the input tree tells us whether we have seen this
set of active disks before. The shared output tree answers a
different question. Do two sets of disks cover the same query
points? Even disjoint input sets may give identical answers.

\paragraph{Invariant.}
Write $A_u$ and $B_u$ for the input and query labels at node $u$.
A request with input $Z\subseteq A_u$ returns an identifier for exactly
\[
 Q_u(Z)=\{s\in B_u:\text{some disk with label in }Z\text{ covers }s\}.
\]
This answer excludes all disks dropped at ancestors. At the root
it is precisely $Q(X)$. Each call receives a complete
input version in its own label order. A terminal node uses its table,
including the case $A_u=\varnothing$. An internal node returns a
stored answer on a full match.

\paragraph{The invariant for a child.}
Fix a child $v$ with cell $C$. In the record for $Z$ at $u$ we store
the number $a_C$ of labels in $Z\setminus A_v$ whose coverage
regions contain $C$, the input version
$X_C$ on the conflict list $A_v$, and the identifier of the covered
subset of $B_v$. The record must satisfy
\[
                  X_C=Z\cap A_v
                  \qquad\text{even when } a_C>0.
\]
For example, let $C$ contain three query points $p,q,r$. Disk
$D$ contains $C$, and disk $E$ covers only $p$ in $C$. Starting
with no active disks, consider the following three updates.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
Update & $a_C$ & $X_C$ & Covered points & Query the child?\\
\midrule
Insert $D$ & 1 & $\varnothing$ & $\{p,q,r\}$ & No\\
Insert $E$ & 1 & $\{E\}$ & $\{p,q,r\}$ & No\\
Delete $D$ & 0 & $\{E\}$ & $\{p\}$ & Yes\\
\bottomrule
\end{tabular}
\end{center}
The second update leaves the output unchanged. Recording $E$ then
is what lets us recover the right answer in the third step.

\paragraph{Creating a record.}
On a miss, use the prefix rule of Section~\ref{sec:previous}
at the current node. Copy the chosen record, sharing its input
trees. Each child chooses its own predecessor when it receives a new
request. If we start
from the empty set, use zero counts and empty versions. For each
disk in the difference between the predecessor and $Z$, examine
each child cell $C$. Adjust $a_C$ if the disk contains $C$, update
$X_C$ if it conflicts with $C$, and do nothing if it misses $C$.
The stored local index locates the disk in the child's input tree.
These updates preserve the invariant in the new record and leave
the predecessor unchanged.

After all edits, compute the answer for each child by
\[
 Q_u(Z)\cap B_v=
 \begin{cases}
 B_v &\text{if }a_C>0,\\
 Q_v(X_C)&\text{if }a_C=0 .
 \end{cases}
\]
In the first case use the precomputed full identifier. In the
second, submit $X_C$ directly to $v$, even if the last request
at $v$ concerned a completely different input. There is no need
to replay edits made while the cell was covered.

When $a_C=0$, every disk of $Z$ outside the conflict list misses $C$.
This proves the formula even if several conflicting disks together
cover all of $B_v$. Store the tuple of the resulting identifiers
in the parent's record and return its canonical output identifier.
Since the children partition $B_u$, induction proves the invariant.

\paragraph{Which inputs can reach a node?}
Only completed versions are submitted recursively. For a root request
$X$, the input to any node $u$ reached by it is exactly $X\cap A_u$,
by the nested conflict lists. Intermediate versions created while
editing the copied record never become requests. Reusing a stored
answer may suppress calls but cannot introduce a new input.

Build the cuttings first, then choose the node permutations independently.
Condition on the hierarchy and on $\mathcal X$. At each node $u$ the
possible inputs are the restrictions $X\cap A_u$ of all
$X\in\mathcal X$. This fixed family inherits the cubic bound.
Estimate~\eqref{eq:flips} holds uniformly over the order in which
these inputs arrive, even if only some of them reach $u$.

\subsection{Cost of the hierarchy}\label{sec:node9}

\paragraph{Work at one node.}
Fix the hierarchy. Let $k$ be the number of input labels at a
nonterminal node and $p$ the number of possible restrictions there.
A node may receive far more than $p$ requests.
The important distinction is that only the first request for a
given input can generate requests at its children. We separate the
cost of submitting each request from the cost of answering a new one.

\emph{Submitting a request.} The caller supplies an input identifier
and pays $\Ot(1)$ for the lookup, whether it succeeds or fails.
A hit ends the call. The $K$ root lookups are charged separately.
Every other lookup is made while creating a record at the parent.

\emph{Creating a record.} A miss creates one record at the receiving
node. Copying the predecessor record, updating the prefix dictionaries
and submitting at most one request per child cost $\Ot(1)$ in total
for fixed $c$. In addition, each predecessor edit costs $\Ot(1)$
to list and apply to the child counts and input versions. No edit
by itself triggers a recursive call.

Only sets actually encountered create records, at most $p$ in all.
Here we charge the distance from each new input to its chosen
predecessor.
By~\eqref{eq:flips} the
expected work to create all records at the node, including child lookups, is at most
\begin{equation}\label{eq:node9}
             \Ot(p+kp^{2/3})=\Ot(kp^{2/3}),
             \qquad p\le Ck^3.
\end{equation}
Here $p^{1/3}=O(k)$ absorbs the cost of creating the records.
Consequently the expected work per nonterminal node is $\Ot(k^3)$.
At depth $i$ the resulting bound is
\[
       \Ot\big(c^{(3+\eta)i}(m/c^i)^3\big)=\Ot(m^3c^{\eta i}).
\]
There are at most $\lceil\log_c m\rceil+O(1)$ levels. Construction
fits the same bound since input work is linear per node and query
labels are disjoint at each level. This includes the terminal
tables, which have constantly many entries per assigned point.
Summation gives $\Ot(m^{3+\eta})$ for arbitrary $\eta>0$.
Adding $\Ot(K)$ for root lookups proves Lemma~\ref{lem:cover8}.
In particular, if the caller makes a random number of requests,
the lookup term in the expectation is $\Ot(\mathbb E K)$.
The bound on new records holds uniformly over request orders,
so no conditioning on $K$ is needed.
\hfill$\square$

\section{Building the state records}\label{sec:assemble}
Consider first a large piece. Suppose that we already have the state
of every target at the end of round $j-1$. To start round $j$ we
need the restriction of each of those states to each group's input
set. For small groups we can also compute all the corresponding
answers in advance, as part of the state record. Large groups will
use their input restrictions together across targets in
Section~\ref{sec:local}.

\subsection{Preparing the inputs together}

Represent a state by a canonical binary tree on the outputs, using
Section~\ref{sec:versions}. Give the boundary its own subtree and the small groups
a combined subtree formed by joining their coverage output trees
with a balanced tree. Give each large group one subtree
on its output labels. Join these parts by a balanced tree, omitting
empty parts. At a fixed node, two subsets have the same identifier exactly when
they are equal. A coverage node of constant degree can be replaced by
a binary tree of constant size.

The apparent difficulty is extracting $X\cap A$ for every group
from a state $X$. Scanning the piece separately for every column
would defeat the purpose of storing pointers. Instead use the
predecessor construction of Section~\ref{sec:previous}. For each distinct completed
state store a persistent array of roots representing $X\cap A$ for
all groups. Use a balanced binary tree with one leaf per group.
Reading a root or replacing it by copying a path takes logarithmic
time. Each root belongs to the input tree of its own group.

The record also stores the combined small-group answer to the
neighborhood test. If $X=X_{j-1}(t)$, this is the small groups'
contribution to round $j$, before the possible insertion of $t$.
It depends only on $X$, so we can prepare it once for all uses of $X$.

On first seeing a nonempty $X$, find an earlier state $Y$ by matching random
prefixes of a permutation of $P$, as in Section~\ref{sec:previous}. Choose this permutation
uniformly and independently of the local samples below. The auxiliary
prefix identifiers of Section~\ref{sec:previous} work with the fixed
output tree. Maintain them also when the small-group structures
create output identifiers. Initialize the empty state with empty
inputs and answers. Copy the array and small-group
answer of $Y$ by sharing, then list the changes in $X\triangle Y$.
Each edit affects only $O(\log n)$ group input roots. Update these
by path copying. For every affected small group submit its final
root to the coverage structure of Lemma~\ref{lem:cover8} and replace its output
subtree. The lookup uses the new root directly, regardless of which input
the group saw last. A large group uses an input tree
in the sample order specified in Section~\ref{sec:local}
or Section~\ref{sec:unit}. Its output will be computed in
a batch over the targets.

\paragraph{Which records count?}
Fix the groups, coverage trees and input orders before the first
round. In round $j$ we read the records for $X_{j-1}(t)$, compute
the group outputs, and combine them with the boundary and any
singleton insertions. Only then do we register $X_j(t)$. In
particular, a partial union never enters the predecessor dictionary.
Only completed states require these records. For the analysis take
the fixed family of all $X_j(t)$ in the piece, whether or not
we visit them all. By Theorem~\ref{main} its restriction to any
$r\ge1$ vertices has size $O(r^3)$, and its size $p$ satisfies
\eqref{eq:states}.
By~\eqref{eq:flips}, the expected number of predecessor
edits in a piece is $\Ot(Mp^{2/3})$. The same estimate covers the
number of records since $p=O(M^3)$. Thus the total expected work
outside the coverage structures and the large-group batches, apart
from the target scans and events, is
\[
 \Ot\left(\sum_P M(nb)^{2/3}\right)=\Ot(n^{16/9}).
\]
Each unchanged small group inherits its answer from $Y$.
To locate the affected groups, store with each vertex the list of
groups in which it is an input, together with its local indices.
Charge each submission to one edit affecting that group. Each
edit receives $O(\log n)$ charges, so all lookups fit the same bound.
The fixed family for a small group consists of all restrictions
of the true states to its input labels. Lemma~\ref{lem:cover8} charges, beyond
the lookups and edits, $\Os(\sum_{m<b^2}m^3)=\Os(nb^4)$ over all
small groups, since $\sum m=\Ot(n)$.

\subsection{Small pieces: skipping rounds}\label{sec:jumps}
For $M<b^2$ take $A=B=P$. The output tree of this single coverage
structure serves as the state tree. Given a completed state $X$,
prepare its input version by the same predecessor method as above.
Now $Q(X)=H(X)$, since the closed neighborhoods are taken in
$G[P]$. The total extra coverage cost is $\Os(\sum M^3)=\Os(nb^4)$
over these pieces. We still have to avoid examining every target
in every round. The event lists in~\eqref{eq:oraclestep} tell us
when the search needs outside information.

\paragraph{Rounds that need a list.}
For each $t$ mark the rounds with $E_j(t)\ne\varnothing$ and
also mark $-b-1$ and $b$. Store their indices and states in order.
The last state is $P$. Each boundary vertex contributes to just one
list per target. Over all pieces the number of marks and list
entries, and the time to sort them up to logarithmic factors, are
bounded by
\[
 O\left(n\sum_P(1+|\partial P|)+n\right)=\Ot(n^2/b).
\]
Between two consecutive marks the only operation is $H$.
Thus two searches in the same state evolve identically until the
next mark of either search, even if their targets and clocks differ.

\paragraph{Skipping rounds.}
Suppose consecutive marks are at rounds $a$ and $d$. From the
state at $a$ advance $d-a-1$ rounds by $H$ alone, in decreasing
powers of two given by the binary expansion of this gap. Then
apply~\eqref{eq:oraclestep} once at $d$.

For a jump of length $2^i$ from $X$, store a pointer to
$H^{2^i}(X)$ indexed by $X$ and $i$. On a miss compute two
successive half jumps recursively, or evaluate $H$ if $i=0$.
Keep both half jumps. A jump computed for one target is valid
for any other target starting in the same state, provided that its
own gap is long enough. We request jumps only inside unmarked gaps,
so every start and end state is a genuine graph ball restricted to
$P$. At a marked round the intermediate set $H(X)$ may lack some
boundary vertices. We add the entire list before using it as a new
state. This distinction is important for the counting argument.

Keep the list of jumps in each gap. There are $O(p\log(2b))$
possible jump entries per piece. Each newly computed entry makes
at most two recursive calls. Top-level calls cost polylogarithmic
time per mark apart from computing new entries. Since $p=O(M^3)$,
the cost of initializing and filling the jump tables fits the
state-record bound above. The marks and their lists cost
$\Ot(n^2/b)$ in total.

\section{Large groups: a common order for inputs and outputs}\label{sec:local}
We now give the remaining step for a large piece. For every large
group and target we have the input root for $X_{j-1}(t)\cap A$.
Think of these roots as columns. In row $v$ the ones are the targets
that have already reached $v$. For each $s\in B$ we must take the
union of rows at disks meeting $s$, then add the possible singleton
from~\eqref{eq:union}.

\subsection{Searching a block recursively}\label{par:weightedblocks}
Consider four positions. Two disks meeting $s$ might carry
$\{1,3\}$ and $\{2,4\}$. Their union covers all four positions,
although neither disk alone suffices. Give the positions distinct
colors. Each maximal interval of a row gives one disk carrying a
consecutive range of colors. Theorem~\ref{thm:interval}, proved in
Section~\ref{sec:rainbow}, tests whether the disks meeting $s$
supply every color. For $p$ such records and $h$ colors the
preprocessing time is $\widetilde O_\varepsilon(ph^{1+\varepsilon})$
and the query time is logarithmic.

We adapt the block reduction of Bae et al.~\cite[Lemma 18]{bae}.
The important change is the cost of an incomplete answer. We
subdivide a block instead of inspecting all its positions.
This saves a factor of $h$ on the output intervals.
\begin{lemma}\label{blocks}
Let $m$ input disks carry subsets of $w$ ordered positions, given by
maximal intervals. For each of at most $m$ query disks, report the
maximal intervals of the union carried by the input disks meeting it.
Write $I$ and $J$ for the total numbers of input and output intervals.
For integer $h\ge1$ the time is
\[
 \widetilde O_\varepsilon\big(m+mw/h+h^{1+\varepsilon}I+J\big).
\]
\end{lemma}
\begin{proof}
Partition the positions into blocks of size $h$, with a possibly
shorter last block. Each block is the root of a binary tree.
At a node, classify a row as full if it contains the whole block,
partial if it
meets the block without containing it, and empty otherwise. Store
additively weighted nearest-site diagrams for the full rows and for all nonempty
rows. On the partial rows build the structure of Theorem~\ref{thm:interval}, with one
disk record per clipped interval and the positions of the block as colors.
When there are no partial rows, their collective coverage test
always fails and requires no structure. Stop building the tree
at such a node. An empty diagram always answers negatively.

We say that a row meets the query disk if its disk does.
If no nonempty row meets the query disk, return the empty answer.
If a full row meets it, or the intersecting partial rows collectively
supply every color, return the whole block. In the remaining case
the answer is nonempty and incomplete. Instead of testing each position,
bisect the block and visit both children.

Build the child structures in advance by passing down only the partial
rows, clipping their intervals to each child and classifying them anew.
A row omitted because it was empty contributes nothing below that node.
A row omitted because it was full cannot meet any query disk that
descends past that node. Induction thus shows that every visited node
returns the true union restricted to its positions. In particular,
the structure at a child is shared by all queries reaching it. Single positions
always resolve without descent. Visit children left to right and merge
adjacent reported intervals.

The root lists take $\Ot(m+mw/h+I)$ time to form by traversing the
blocks met by each interval. At any fixed depth each partial fragment
contains an original interval endpoint. Blocks at that depth are
disjoint, so at most $2I$ such fragments occur. Each yields at most
two child fragments, including those becoming full. Thus all nonroot
lists and ordinary diagrams cost $\Ot(I)$ in total, with empty children
represented implicitly. Theorem~\ref{thm:interval} costs at most
$\widetilde O_\varepsilon(ph^{1+\varepsilon})$ for $p>0$ partial
fragments at a node. Summing over the logarithmically many depths
gives $\widetilde O_\varepsilon(h^{1+\varepsilon}I)$.

For each query, every node that branches contains a change of the
true output bit between consecutive positions. At any depth there
are at most $2J$ branching nodes over all queries. Every nonroot visit
is a child of such a node. Including the root visits gives the bound.
\end{proof}

\subsection{Which targets need a search?}\label{sec:band}
Fix a large group. Choose $a\in B$ and compute $d(a,t)$ for all $t$.
If $t$ enters the row of $a$ in round $l$, it enters every
other row in the group within $R$ rounds of $l$, by
Lemma~\ref{lem:groups8}. Group the targets by this prediction.
\[
 \ell(t)=d(a,t)-d(z,t),\qquad T_l=\{t:\ell(t)=l\}.
\]
Thus $-b\le l\le b$. In round $j$ only layers with $|j-l|\le R$
require geometric queries. Below this band $j-1-l\ge R$,
so all input rows are full there. Above it all outputs are empty.
For a target in $T_l$ write
$u=j-l$. The two bits of interest are
\[
 \underbrace{[d(v,t)\le d(a,t)+u-1]}_{\text{input at }v\in A},
 \qquad
 \underbrace{[d(s,t)\le d(a,t)+u]}_{\text{true output at }s\in B}.
\]

For instance, when $l=7$ and $j=6$ the input threshold relative
to $d(a,t)$ is $-2$ and the output threshold is $-1$.
In the next round $-1$ becomes the input threshold. As $j$ increases,
the band moves forward by one layer per round. Each target
therefore participates in at most $2R+1$ bands.

\subsection{Two samples, only one of which requires searches}
Let $\sigma$ and $\rho$ be the smallest powers of two at least $b$
and $n^{1/3}$, respectively. Here $\rho=\Theta(b^2)$. Draw independent uniform samples with
replacement, $\sigma$ vertices from $B$ and $\rho$ from $A$.
Run BFS from the sampled outputs. For the inputs, order the leaves
of the group's tree by first appearance in the input sample,
appending unsampled labels in any fixed order. This takes
$\Ot(m+\rho)$ time once per group. Reuse both samples in every round.

In each active layer sort the targets lexicographically by the key
\[
 \big(\underbrace{\text{sampled output bits}}_{\sigma\text{ bits in sampling order}},
       \underbrace{\text{input column}}_{\text{one tree root}}\big).
\]
Compare the second components in the lexicographic order of their
leaf bits, never by the numerical values of the identifiers. Break remaining ties by target label.
The sampled output bits are known from the BFS runs. The input
column is the root for $X_{j-1}(t)\cap A$ in the preceding state
record. To compare two such columns, descend to the first unequal
leaf, skipping the left subtree whenever its identifiers agree.
Equal roots are recognized immediately. Otherwise a comparison
of the input columns takes logarithmic time. The second sort respects the
order of the $\rho$ sampled bits, since a repeated label can never
be the first difference. Reading those $\rho$ bits separately
for every target would be too expensive.

For example, if the input sample is $v_3,v_1,v_3,v_2$, the tree
starts with $v_3,v_1,v_2$. Two columns agreeing at $v_3$ and $v_1$
must agree at the repeated $v_3$. The next possible difference
is at $v_2$. Any later leaves only break ties in the sample.

\paragraph{Why one sorting rule gives two bounds.}
Fix $u$ with $|u|\le R$. Consider together all layers $l$ for which
$j=l+u$ is scheduled. Each target occurs at most once for this $u$. Its layer fixes
$l$, which in turn fixes the round. This is why we can apply the
sampling lemma once per $u$ across all rounds.
Condition on the decomposition and grouping. The two bit formulas
above define fixed matrices on these targets,
regardless of when their columns become available. Within each layer
the actual sort uses exactly the same samples as a simultaneous sort
of these matrices would use.

For any $r$ input or output tests the pattern count, including the
layer, is $O((r+b)^3)$. In Theorem~\ref{main} use center $t$, parameter
$k=d(a,t)$, weight $u-1$ for an input and $u$ for an output.
Add the sites $(z,i)$ for $-b\le i\le b$. They test
$-\ell(t)\le i$, so their bits identify the layer. This explains
the choice of offsets. The layer and all tests use the same $k$.

First apply Lemma~\ref{lem:sample} to the output matrix with $q=b$.
The input sort only breaks ties in the output sample. The expected
output run count, summed separately within layers, is
\[
 \Ot\big(|B|(n/\sigma+\sigma^2+b^3)\big)
       =\Ot\big(|B|(n/b+b^3)\big).
\]
Now condition on the output sample. Split each layer into classes
of equal sampled output bits. The classes are consecutive, and
within each the order respects the independent input sample.
Thus each class can serve as a layer in a second application of the sampling lemma. For $r$ input tests the
pattern count including the class is
$O((r+\sigma+b)^3)$ by the same argument, adding the $\sigma$
output sites. Lemma~\ref{lem:sample} with $q=b+\sigma$ bounds the expected input
run count, even counting runs separately in every class, by
\[
 \Ot\big(m(n/\rho+\rho^2+(b+\sigma)^3)\big)
      =\Ot\big(m(n/b^2+b^4)\big).
\]
Concatenation can only merge runs. The number of $u$ values is
$O(\log n)$, and $\sum m=\Ot(n)$. Thus, over all groups processed
this way and all rounds, the expected input and output counts
are $\Ot(n^{5/3})$ and $\Ot(n^{11/6})$, respectively. The union
before singleton insertion differs from the true output by at most
one position per row per round. This adds at most $O(nb)$ runs.

\paragraph{Closing the round.}
Concatenate the sorted layers in layer order. Compare successive
input roots to list the input runs, with empty sentinels at the ends.
Apply Lemma~\ref{blocks} with $h=b$ to this band, skipping it
if empty. Insert the required singletons. Indeed, if $t=s\in B$
and $j=-d(z,t)$, then $|j-\ell(t)|=d(a,s)\le R$, so the insertion
always falls in the band.
Sweep the resulting output intervals to recover a canonical output
root for every target in the band. Outside the band use the full
or empty root. Index these roots by target label, so the local
order can now be discarded. For each target combine the large-group
roots, the saved small-group answer and the current boundary root.
Apply any small-group singleton to this copy only. This produces
exactly $X_j(t)$ and completes the induction.

There are $\Ot(n/b^2)$ large groups. Per group, sampled searches
cost $\Ot(nb)$ and scanning all targets in each round costs
$\Ot(nb)$ in total. The $\sigma$-bit comparison keys need only be
formed on active layers, where each target appears $O(\log n)$ times.
Thus sorting also fits $\Ot(nb)$ per group. Each root is
retrieved from a persistent array in logarithmic time. Listing the
changes between consecutive roots costs polylogarithmic time per
target and per input endpoint. The output sweep costs the same per
target and per output endpoint. Replacing each large-group
subtree once per target per round costs $\Ot(nb)$ per group.
The combined small-group root and the boundary root each require
one pointer per target per round per large piece, even when that
piece has no large groups. This costs $\Ot(n^2/b)$, including the path copying needed for
boundary events and singletons. For a group with $m$ inputs, the band widths $w$ sum to $\Ot(n)$.
Thus the $m$ and $mw/h$ terms of Lemma~\ref{blocks} together cost
$\Ot(mb+mn/b)$ per group, or $\Ot(nb+n^2/b)$ in total. The remaining interval costs are
\[
 \widetilde O_\varepsilon\big(b^{1+\varepsilon}n^{5/3}
                               +n^{11/6}\big)=\Os(n^{11/6}).
\]
Here only input intervals carry the factor $b^{1+\varepsilon}$.
This is exactly where recursive block searches are needed.

\section{Computing eccentricities and answering distance queries}\label{sec:oracle}
For a large piece we now have a pointer to each state in each
round. For a small piece we have pointers at marks and the jumps
connecting them. Both descriptions are exact by induction from
the initial empty states using~\eqref{eq:oraclestep} and~\eqref{eq:union}.
We use them in two ways. A distance query follows one target
through time. Computing eccentricities requires combining information
from all targets without visiting every source--target pair.

\subsection{Distance queries}

\paragraph{Constant-time membership.}
For each new state $X$ also store its bit vector as a persistent
array of fanout $f=\lceil n^{1/24}\rceil$ for $n\ge2$. Its height
is at most 24. Precompute the child indices on the path to each
vertex, so a lookup takes worst-case constant time. Start from
the array for $Y$ and copy the path for each listed change. Each
node copy costs $O(f)$, including all child pointers. Empty
subtrees can share a single empty node at each height.

Using the predecessor edit bound of Section~\ref{sec:assemble},
the expected total construction time and space for these arrays are
\[
 \Ot\big(n^{1/24}n(nb)^{2/3}\big)
 =\Ot(n^{131/72})=\Ot(n^{11/6}).
\]
For a query $(s,t)$ use the piece containing $s$. In a large
piece binary search the states of $t$ for the first one containing
$s$. Add $\omega(t)$ to the resulting round number.

\paragraph{Searching a small piece.}
Binary search the marks of $t$ for the first state containing
$s$. Let its round be $d$ and the preceding mark be $a$. We know
$s$ was absent at $a$. Examine the jumps across the gap in order,
skipping a jump if its end state still omits $s$. At the first jump
whose end state contains $s$, descend through its two halves. The
midpoint test tells us which half contains the first arrival. If no
jump reaches $s$, it arrives at $d$. The search is valid because the states
only grow.

There are $O(\log(2b))$ jumps to examine and at most one descent
of depth $O(\log(2b))$. All pointers needed for this descent were
stored during preprocessing. Thus the search takes $O(\log(2n))$
time, including the binary search and the addition in~\eqref{eq:oracleclock}.

\paragraph{A query on a path.}
For illustration, take $b=14$ and let $G[P]$ be a path $v_0,\ldots,v_{14}$ whose
only boundary vertex is $z=v_0$. Suppose $t$ lies outside $P$ and
$d(z,t)=20$. The marks are $-15$, $0$ and $14$. The search first
enters $P$ at round zero, and $X_j(t)=\{v_0,\ldots,v_j\}$ for
$0\le j\le14$.

For $s=v_{10}$ the first mark containing $s$ is $14$. Starting
at round zero, we have thirteen unmarked rounds to search, with
jumps of lengths $8$, $4$ and $1$. Round $8$ misses $s$ and round
$12$ contains it. We therefore split the second jump. Round $10$
contains $s$ and round $9$ misses it, so the answer is $20+10=30$.
For $s=v_{14}$ all three jumps miss, and the final mark gives
the answer $20+14=34$.

\paragraph{What the oracle keeps.}
Keep the piece and local index of every vertex, each piece's
representative distances and the membership arrays with the precomputed
child indices. Index each completed state and let the round tables,
marks and jump endpoints refer to these indices. A query record
needs only the membership root and, in small pieces, the jump table.
This preserves sharing. The geometric data structures and construction
trees can be discarded after extracting eccentricities. Thus the
expected retained space is $\Ot(n^2/b)$.

\paragraph{Enforcing the space bound.}
The size $S$ of the retained data satisfies
$\mathbb E[S]=\Ot(n^2/b)$. This bound concerns the finished oracle.
Fix an upper bound $B(n)$ of this order on $\mathbb E[S]$.
If $S>2B(n)$, repeat the construction with fresh randomness.
By Markov's inequality each trial succeeds with probability at
least $1/2$. The expected total time is at most twice the expected
time of one trial, since reaching a trial depends only on the
previous trials.

\subsection{Eccentricities from missed rounds}
Querying every source--target pair would take quadratic time even
with constant-time queries. We can use the states directly, by the identity
\[
 d(s,t)=\max_{\substack{-b-1\le j\le b\\ s\notin X_j(t)}}
                      \big(j+1+d(z,t)\big).
\]
The initial round ensures a nonempty maximum, and the last missed
round immediately precedes arrival. For every explicitly stored
occurrence at round $j$, send the value $j+1+d(z,t)$ to its state
root. At every root keep only the largest value received.
Initialize all maxima to $-\infty$. Include the empty initial state
even for a target that arrives in the first scheduled round.

For a small piece, some occurrences are implicit. A jump of length
$2^i$ starting in round $a$ must account for rounds $a+1$ through
$a+2^i$. Send $a+1+d(z,t)$ to its jump entry. Keep a maximum at
each entry and process lengths in decreasing order. For $i>0$,
send the value unchanged to the first half and increased by
$2^{i-1}$ to the second half. For $i=0$, add one and send the result to the endpoint state. The occurrence starting at $a$ contributes $a+2+d(z,t)$ there. Both half entries were retained by the
jump construction. All occurrences of an entry have identical
intermediate states at identical relative times. Taking maxima
therefore commutes with this propagation. A jump excludes its starting round and includes its endpoint.
Thus the marks and the jumps between them account for every round
exactly once for each target.

Finally traverse the directed acyclic graph of completed state roots
and their output subtrees. Propagate each node's maximum to its
two children, processing parents before children. Identifiers are
local to a fixed node of the underlying tree, so sharing never mixes
different vertex labels. Read the maximum at the zero leaf of each
source. It is precisely the largest value sent by a state omitting
that source, hence its eccentricity. To avoid a special case at a full or empty node, retain its
two child identifiers as well, down to the leaves. This pass uses
the construction trees before they are discarded. Its time is linear in the retained
occurrences, jump lists and constructed nodes.

For example, if $\omega(t)=20$ and $s$ first appears in round
$10$, the last missed round contributes $9+1+20=30$. Later rounds
send larger values, but none can reach the zero leaf of $s$.

\subsection{Total cost}
The factor $b$ in the input cost of the recursive block test is
the reason to refine the order beyond the sampled outputs. With
$\Ot(n^{11/6})$ input runs, this factor would bring the bound back
to quadratic. The second sample reduces the input count to
$\Ot(n^{5/3})$ without requiring a second batch of BFS runs.

The table gives the expected costs. It suppresses polylogarithmic
factors and the arbitrarily small polynomial losses in the coverage
and interval-color structures. Here $b=\lceil n^{1/6}\rceil$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Operation & Estimate & Exponent\\
\midrule
Boundary distances, events and marks & $n^2/b$ & $11/6$\\
Large-piece state pointers & $(n/b^2)nb$ & $11/6$\\
Small groups and small pieces, coverage & $nb^4$ & $5/3$\\
State records and predecessor edits & $n(nb)^{2/3}$ & $16/9$\\
Persistent membership arrays & $n^{1/24}n(nb)^{2/3}$ & $131/72$\\
Sampled searches, sorting and scans & $(n/b^2)nb$ & $11/6$\\
Root block tests & $nb+n^2/b$ & $11/6$\\
Block construction from partial rows & $b\,n^{5/3}$ & $11/6$\\
Reporting and assembling outputs & $n^{11/6}$ & $11/6$\\
\bottomrule
\end{tabular}
\end{center}

The choice of $b$ balances the cost $n^2/b$ of the boundary
searches with the cost $bn^{5/3}$ of processing the input
intervals, up to the allowed losses. The exponent for membership
arrays is smaller than the target by
$1/72$. The extra factor $b^\varepsilon$ in block construction
is allowed in preprocessing time. Neither the geometric structures
nor the canonical construction trees enter the oracle's retained
space. The propagation of maxima uses these trees once and fits
their construction budget.

The largest eccentricity gives the diameter, completing the proof
for connected graphs.

\paragraph{Disconnected graphs.}
For disconnected graphs first find the components in $\Ot(n)$
time. Start with singletons. In each phase order the disks by
current component and use the tree of Section~\ref{sec:arb} for
testing intersections outside a cluster. Each component with an
outgoing edge chooses one such edge. Merge along the chosen edges.
Within each true component with more than one current part the
number of parts drops by at least half, so logarithmically many phases
suffice. Build the oracle separately in each component, handling
singletons directly. Queries across components return infinity,
and all eccentricities and the diameter are infinite when the graph
is disconnected. Since $\sum_C |C|^{11/6}\le n^{11/6}$ over the
components $C$, summing their bounds proves
Theorems~\ref{thm:main} and~\ref{thm:oracle}.\hfill$\square$

\section{A faster algorithm for unit disks}\label{sec:unit}
We prove Theorem~\ref{thm:unit}. We keep the shifted searches and
the state records of Sections~\ref{sec:algorithm}--\ref{sec:assemble}.
The diameter bound $b$ on each piece increases from
$\lceil n^{1/6}\rceil$ to $\lceil n^{1/5}\rceil$. This reduces
the cost of boundary searches to $\Ot(n^{9/5})$. To keep the
large groups within this budget, we reduce the cost per input
interval from roughly $b$ to $\Ot(\sqrt b)$. We also use a
planar cutting for small groups and small pieces.

In Section~\ref{par:weightedblocks} we asked whether a source disk
meets an input disk of every color in a block. Now we divide each
source disk into four parts and report the runs of positions reached
through each part separately. Two parts might supply the odd and
even positions, respectively. Neither would cover the block on
its own, and the four lists could be much longer than their union.
So we need a bound on the sum of their lengths, measured in runs.

We first show how to count all four kinds of rows together
(Lemma~\ref{joint}). We then give the cheaper geometric test for
one part (Lemma~\ref{test}) and show how to order the targets while
respecting their rounds (Lemma~\ref{layers}).

\subsection{The one round that matters}
Assume the graph $G$ is connected, scale the disks to radius $1/2$
and identify vertices with their centers when measuring Euclidean
distances. Write $D_v$ for the disk of $v$ and $d$ for graph distance.
Use the partition, representative $z$ of each piece $P$, and shifted
states of Section~\ref{sec:algorithm} with $b=\lceil n^{1/5}\rceil$. Thus
\[
 X_j(t)=\{v\in P:d(t,v)\le d(z,t)+j\},\qquad -b-1\le j\le b.
\]
Keep the cutoff $b^2$ for both pieces and groups. In each large
piece partition the interior sources by a fixed square grid of
cell diameter at most $1/100$. For a nonempty group $B$ in one
cell take $A$ to be the vertices of $P$ in cells at minimum
distance at most one from that cell. Use a fixed positive cell
size, say side $1/200$. Each vertex belongs to constantly many
input sets within its piece, $\sum m=O(n)$ for $m=|A|$, and
$N[s]\subseteq A$ for $s\in B$. Grid cells can be assigned by
sorting and sweeping with constant-width strips in each coordinate
if floor operations are unavailable. More precisely, start a new
strip at the first unassigned coordinate, use width $1/200$, and
repeat. Only constantly many such strips meet any unit interval.
Use the products of the two strip families as cells.
Store occupied cells by their pair of strip indices. For each
occupied cell only constantly many index pairs need be checked,
so forming all groups takes $\Ot(n)$ time.

Only groups with $m\ge b^2$ need the new procedure.
Fix one such group. Let $o$ be the center of a member of $B$, taken
as the origin. For every target $t$ put
\[
 q(t)=d(t,B),\qquad \ell(t)=q(t)-d(z,t).
\]
Since $B$ is a clique, its members are at distance $q(t)$ or
$q(t)+1$ from $t$. In the clock of the piece, the output is empty
before round $\ell(t)$ and full afterwards. Only round $\ell(t)$
requires a search. The triangle inequality gives $-b\le\ell(t)\le b$.

\paragraph{Finding the first round.}
Run BFS from any $a\in B$. For a target $t$ at level $i$,
$q(t)$ is either $i$ or $i-1$. Mark precisely the targets for
which it is $i-1$. Leave $a$ unmarked. At each subsequent level
mark all members of $B$ and all neighbors of marked vertices at
the preceding level. Indeed, a path of $i-1$ hops from $B$ to
level $i$ must start at level one and advance at every step.
Conversely, tracing the marks back gives such a path. A nearest-site
diagram on the marked vertices of each level tests adjacency for
the next level. The total time per group is $\Ot(n)$.

\paragraph{The input to the search.}
If $q(t)=0$, the answer in round $\ell(t)$ is the singleton $\{t\}$.
Suppose $q(t)>0$. At the start of round $\ell(t)$ the input
root in the preceding state record represents
\[
                 Y_t=X_{\ell(t)-1}(t)\cap A.
\]
The source $s\in B$ is reached precisely when $D_s$ meets some
$D_v$ with $v\in Y_t$, by the last edge of a shortest path.
If $Y_t$ contains a center at distance less than $0.98$ from $o$,
the answer is full. Detect this by maintaining a count in each
input tree, adding only constant work per copied node. In what
follows discard these full answers and the singleton cases from
the lists to be processed, restoring them by target label at the end.

\paragraph{Why we can remove the central disks.}
Let $L$ be the vertices of the \emph{whole graph} at distance
less than $0.98$ from $o$. They all meet every source in $B$, so
$L\subseteq A$ because these sources are interior. For each
remaining target the entire ball of radius $q(t)-1$ about $t$ in
$G$ avoids $L$. In particular all shortest paths of length at most
$q(t)-1$ from $t$ survive deletion of $L$. Deleting $L$ will let us analyze a single auxiliary graph for
all the remaining targets. The algorithm itself uses the original
distances throughout.

\subsection{Four tests with one cubic bound}
Let $Q$ range over the four closed quadrants about $o$, in a
single coordinate system. Write $K_{s,Q}=D_s\cap Q$. Define
\[
       F_{s,Q}(t)=[\,K_{s,Q}\cap D_v\ne\varnothing
                               \text{ for some }v\in Y_t\,].
\]
Their disjunction over $Q$ is the desired bit. Points on an axis
can be counted twice without affecting this disjunction.

\begin{lemma}\label{joint}
For the remaining targets, any $r\ge1$ rows chosen from the input
bits $[v\in Y_t]$ and the four kinds of output bits $F_{s,Q}(t)$
give $O(r^3)$ different column patterns, before including layer indices.
\end{lemma}
\begin{proof}
Let $G'$ be the intersection graph of the disks $D_v$ for
$v\in V(G)\setminus L$ together with all $4|B|$ clipped disks
$K_{s,Q}$. In particular, we keep disks outside $P$ as well.
Every clipped disk is a compact convex region with nonempty
interior, since $o$ is strictly inside every $D_s$ for $s\in B$.
Thus all the objects are closed Jordan regions.

\paragraph{Checking the geometric hypothesis.}
We verify the condition of Theorem~\ref{thm:pseudo} that for two intersecting
regions without containment at least one difference is path connected.

\emph{Two full disks.} This is the usual disk case.

\emph{Two clipped disks.} In different quadrants their intersection
is confined to their boundaries. The interior of either convex
region is connected, and each remaining boundary point can be
joined to an interior point by a segment. In the same quadrant
both original disks contain $o$ in their interiors. On a ray from
$o$ write $R_s$ for the radial extent of $D_s$. The difference
consists of intervals $(R_{s'},R_s]$ in directions with $R_s>R_{s'}$.
For distinct centers the two boundary circles intersect at two
points separated by at least $\sqrt{1-0.01^2}$. Two points in
one quadrant at distance at most $0.51$ from $o$ are at most
$0.51\sqrt 2$ apart. Thus at most one equality direction occurs
in this quadrant. At an interior equality the two radial functions
cross, since the circles meet transversely and neither tangent
passes through $o$. Consequently the directions with $R_s>R_{s'}$
form an interval if nonempty. Following the continuous outer
radius connects all the radial intervals. Identical disks give
identical pieces in this quadrant.

\emph{A full disk and a clipped disk.}
We show $D_v\setminus K_{s,Q}$ is path connected. Rotate coordinates
so $Q$ is the first quadrant. This difference is the union of
$D_v\setminus D_s$ and the two convex sets obtained by intersecting
$D_v$ with $x<0$ and with $y<0$. The first set is nonempty and
path connected. Each nonempty convex set meets it. For example,
if the center $v$ has negative first coordinate, $v$ itself is a
witness. Otherwise $D_v$ meeting $x<0$ implies $0\le v_x<1/2$,
so $|v_y|\ge\sqrt{0.98^2-1/4}>0.51$. The leftmost point of $D_v$
then lies outside $D_s$. The other coordinate is symmetric.

\paragraph{Checking the distances.}
The clipped disks all meet at $o$. Could these new edges let a
search enter one piece and switch to a different one? Fix a remaining
target $t$, necessarily outside $L$, and let $d'$ denote distance in
$G'$. If the first clipped disk on a path from $t$ is $K_{s,Q}$ at
step $i$, replacing it by $D_s$ gives a walk in $G$ to $s$ in $i$
steps. Hence $i\ge q(t)$. There is no step left for a switch on
any path of length at most $q(t)$.

Up to step $q(t)-1$ a search in $G'$ therefore uses only full disks.
Conversely every original path from $t$ of length at most $q(t)-1$
survives deletion of $L$. Thus for $v\in A\setminus L$,
\[
             [v\in Y_t]=[d'(t,D_v)\le q(t)-1].
\]
Inputs in $L$ are constant zero. At the next step,
\[
              F_{s,Q}(t)=[d'(t,K_{s,Q})\le q(t)].
\]
Indeed, on a path of length at most $q(t)$ ending at $K_{s,Q}$,
the penultimate vertex must be a full disk meeting $D_s$. Its
label is in $A$ because $s$ is interior, and thus in $Y_t$ by the
first identity. Conversely any witness in $Y_t$ gives such a path.
All clipped disks contain $o$, and each remaining target reaches
at least one of them along a shortest path to $B$. Thus all
relevant targets lie in one component. Tests in other components
are constant zero. Apply Theorem~\ref{thm:pseudo} in the common component
with parameter $q(t)$ and offsets $-1$ and $0$.
\end{proof}

\paragraph{Computing a sampled row without constructing the auxiliary graph.}
Run BFS in $G$ from $s$. Mark the vertices at distance one whose
disks meet $K_{s,Q}$. In each successive layer mark exactly the
vertices adjacent to a marked vertex of the preceding layer.
This tests for a shortest path starting through the specified
piece of $D_s$. If $d(s,t)=q(t)$ use the mark, and otherwise use
zero. Indeed any witnessing path has length $q(t)$ and is shortest
from $s$. The first layer uses direct tests. On subsequent layers
build an ordinary nearest-site diagram on the marked predecessors
and query the next layer, skipping empty diagrams. Each vertex
contributes to at most one diagram and one query, giving $\Ot(n)$
time including BFS. This rule is needed only for $q(t)>0$.

\subsection{Testing a whole block in one direction}
Fix a quadrant $Q$. Write $(x,y)$ in orthogonal coordinates with
the positive $y$-axis pointing along its inward diagonal. Every
source center lies in $[-0.01,0.01]^2$. For an input $v$ outside
$L$ put $C_v=D_v\cap Q$. For every $p\in C_v$,
\[
       p_y\ge |p|/\sqrt 2\ge (0.98-0.5)/\sqrt 2>0.33 .
\]
Thus within the source square, moving upward can only decrease
the distance to every such $p$. In particular
\[
 D_v\cap K_{s,Q}\ne\varnothing
       \quad\Longleftrightarrow\quad y_s\ge f_v(x_s),
\]
where $f_v(x)$ is the lower endpoint of the vertical section of
$C_v$ enlarged by a disk of radius $1/2$, or $+\infty$ for an
empty section. Indeed whenever that section exists its upper
endpoint is at least $0.33$. The enlarged region is convex. Its
boundary consists of constantly many segments and circular arcs,
obtained by offsetting the lines and circle of $C_v$ and rounding
corners. Empty sets and point sections are allowed. Thus each
$f_v$ has a constant-size description on the source interval.

\begin{center}
\begin{tikzpicture}[scale=0.95,font=\small]
\definecolor{sea}{RGB}{0,100,115}
\definecolor{rust}{RGB}{160,64,20}
\begin{scope}[shift={(-3,0)}]
\fill[sea!14] (0,0)--(1.7,0) arc(0:90:1.7)--cycle;
\draw[sea,thick] (0,0) circle (1.7);
\draw[->] (-1.93,0)--(2.1,0);
\draw[->] (0,-1.93)--(0,2.1);
\draw[rust,thick] (2.1,2.6) circle(1.7);
\draw[->,sea,thick] (0,0)--(1.65,1.65) node[right] {$y$};
\fill (0,0) circle(1.5pt) node[below left] {$o=s$};
\node[sea] at (.83,.38) {$K_{s,Q}$};
\fill[rust] (2.1,2.6) circle(1.6pt) node[above] {$v$};
\node[rust] at (2.1,2.15) {$D_v$};
\end{scope}
\begin{scope}[shift={(4,.35)}]
\draw[->] (-2.65,0)--(2.65,0) node[right] {$x$};
\draw[->] (0,-1.8)--(0,3.55) node[right] {$y$};
\fill[sea!10] (-2,-.48) rectangle (2,.48);
\draw[sea,dashed] (-2,-.48) rectangle (2,.48);
\draw[rust,thick] (-2.25,1.2) .. controls (-1.1,-.8) and (1.4,-.45) .. (2.35,1.35)
node[right] {$f_v$};
\draw[->,sea,very thick] (-.72,-.48)--(-.72,.45);
\fill[sea] (-.72,.32) circle(1.7pt) node[above left] {$s$};
\node[sea] at (0,-1.04) {source strip};
\node[align=center,fill=white] at (0,2.25) {centers whose disks\\meet $C_v$};
\end{scope}
\end{tikzpicture}

\parbox{.94\linewidth}{\small Left, one of the four pieces for a source at
the origin. Right, a schematic view in the rotated coordinates.
Within the narrow strip containing all source centers, moving up
preserves intersection. The strip is enlarged for visibility.}
\end{center}

\begin{lemma}\label{test}
Fix $Q$ and use only disks $D_v$ with $v\notin L$. Suppose
$p$ records each specify one such disk and a nonempty interval of
positions in $[1,k]$, $k\ge1$. After $\Ot(k+p\sqrt{k})$ preprocessing
we can decide in $O(\log(2p+2k))$ time whether, for every position,
some disk carrying that position meets $K_{s,Q}$.
\end{lemma}
\begin{proof}
Writing $I_i$ and $v_i$ for the interval and disk label of record
$i$, the test is precisely
\[
       y_s\ \ge\ \max_{1\le j\le k}\ \min_{i:\,j\in I_i} f_{v_i}(x_s).
\]
An empty minimum is $+\infty$, so a missing position forces failure.
Split the positions into consecutive groups of size
$\lceil\sqrt{k}\rceil$, except possibly the last. For each group
$T$, put records covering all of $T$ in one common list. For
each remaining record meeting $T$, put it in a separate list at
each position of $T$ that it covers. Each record occurs in
$O(\sqrt{k})$ lists, since only the two end groups can be partial.

Let $L_T$ be the lower envelope for the common list and $L_j$
the lower envelope for the separate list at $j\in T$. A position
$j$ has threshold $\min(L_T,L_j)$. Thus the threshold for the
whole group is
\[
 \max_{j\in T}\min(L_T,L_j)=
             \min\left(L_T,\max_{j\in T}L_j\right).
\]
Take the upper envelope of these group thresholds. Binary search
in this final description and compare the resulting value with
$y_s$. The identity lets us use $L_T$ only once per group.

For completeness, a lower or upper envelope of $K$ pieces of these
functions has $\Ot(K)$ complexity and construction time. Merge
overlapping domains on identical supports first. Distinct line or
circle supports meet at most twice, so the usual order-four
Davenport--Schinzel bound applies on open intervals, as in Section~\ref{sec:rainbow}.
One may split circle supports into upper and lower branches.
Handle isolated endpoints by keeping the value at a breakpoint
separately from its two neighboring open intervals. There are
only $O(K)$ input endpoints, and at interior ties the two values
agree. Merge two envelopes in linear time on their common refinement,
including all point values. Divide and conquer gives the stated
construction time. When merging many functions, each inherited
exceptional point can be charged to an input breakpoint at that
level. No numerical perturbation is needed for these envelopes.
In particular the final comparison is non-strict, so tangencies
and contacts on a quadrant boundary count.

We start with $O(k+p\sqrt{k})$ list entries and list headers.
Each envelope is used once at the next stage, and the number of
stages is constant. Thus the total preprocessing time and space
are $\Ot(k+p\sqrt{k})$.
\end{proof}

\paragraph{Reporting all runs.}
Use the recursive block search of Section~\ref{par:weightedblocks}, separately in each
quadrant, with root blocks of width at most $b$. At each node, test
whether any nonempty row meets the clipped disk by the lower
envelope of the corresponding functions. Use another lower envelope
for full rows. For partial rows use Lemma~\ref{test}.
If neither an empty nor a full answer is established, descend to
both children. Only partial rows are passed down, as a full row
meeting the query would have stopped the descent. At a node with no partial rows the two ordinary tests suffice.
Keep this node but omit its descendants. Represent empty lists
implicitly.

For $w$ positions, $m$ inputs, at most $m$ queries, $I$ input
intervals and $J_Q$ output intervals, the time is
\begin{equation}\label{cost}
            \Ot(m+mw/b+b^{1/2}I+J_Q).
\end{equation}
Indeed the sum of all node widths at one depth is at most $w$,
absorbed by $mw/b$ since $m\ge b^2$. Each partial fragment contains
an original interval endpoint, so the total at that depth is at
most $2I$. Every branching query encounters an output change in
its block, giving at most $2J_Q$ such visits per depth. A partial fragment produces at most two child fragments, including
those becoming full. This pays also for the ordinary envelopes at
nonroot nodes. The root lists and visits cost $\Ot(m+mw/b+I)$ as in Section~\ref{par:weightedblocks}.
For an empty layer do nothing. After all four searches, merge the
four sorted lists for each source in linear time in their total size.

\subsection{One order for all four searches}
In a large group sample $\sigma$ rows uniformly with replacement
from $B\times\{Q_1,Q_2,Q_3,Q_4\}$, and independently sample $\rho$
input rows from $A$ with replacement. Round $b$ and $n^{1/3}$
up to powers of two for $\sigma$ and $\rho$, respectively.
Reuse these samples in all layers. In layer $l$ process the remaining
targets with $\ell(t)=l$ at round $l$, sorting first by the sampled
output bits and then by the input tree in order of first appearance
in the input sample. Break residual ties by target label.
As in Section~\ref{sec:local}, the first differing leaf
determines the input comparison. A repeated sample cannot be
the first difference. Thus we need only the sampled BFS rows
and the preceding state records.

\paragraph{Counting patterns together with their layers.}
The layer is defined by a distance in $G$, whereas
Lemma~\ref{joint} counts patterns in $G'$. Simply multiplying its
bound by the number of layers would be too expensive. We show
that $2b+1$ extra tests identify the layer except for three
possible values, which we count separately. The reason is that
a shortest path destroyed by deleting $L$ passes within one hop of $B$.

\begin{lemma}\label{layers}
Among the remaining targets, $r\ge1$ input and directional output
rows give $O((r+b)^3)$ patterns, counting identical patterns in
different layers separately.
\end{lemma}
\begin{proof}
Write $D_0=d(z,B)$ and $\delta(t)=d(t,z)-q(t)=-\ell(t)$.
We have $-b\le\delta(t)\le b$. Since $B$ is a clique, a path
from $t$ to a closest member of $B$, then to a member closest to
$z$ and on to $z$, gives
\[
                       \delta(t)\le D_0+1.
\]
On the other hand, any path from $t$ to $z$ visiting $v\in L$
has length at least $q(t)+D_0-1$. Indeed, the prefix ending at $v$
has length at least $q(t)$ by the exclusion of central disks.
The suffix has length at least $D_0-1$ because $v$ is at distance
at most one from $B$.

Suppose first that $\delta(t)<D_0-1$. Then $z\notin L$, and a shortest
path to $z$ survives in $G'$. No path in $G'$ can shorten this
distance. Map each clipped disk to its original disk and keep
each full disk unchanged. Intersecting regions map to equal or
adjacent vertices, so every auxiliary path projects to a walk in
$G$ of at most its length. Consequently
\[
                  d'(t,D_z)=d(t,z)\quad\text{if }\delta(t)<D_0-1.
\]
If this class is nonempty, $D_z$ lies in the common component
of Lemma~\ref{joint}. Add the $2b+1$ weighted sites $(D_z,i)$ for
$-b\le i\le b$. With the same parameter $q(t)$ as before, they
test $\delta(t)\le i$ on this class, identifying its layer.
Theorem~\ref{thm:pseudo} therefore bounds its patterns including the layer
by $O((r+b)^3)$.

All other remaining targets lie in at most three layers, since
$\delta(t)\in\{D_0-1,D_0,D_0+1\}$. Apply Lemma~\ref{joint} separately
in each. This also covers $z\in L$, when the first class is empty.
\end{proof}

\paragraph{Why the exceptional layers matter.}
Take $B=\{o\}$ with $o=(0,0)$ and three other centers
$t=(0,1)$, $v=(0.6,0.6)$ and $z=(1.5,0.6)$.
Here $q(t)=1$ and $d(t,z)=2$ via $v$. The target survives the
initial test, since $t$ itself is outside $L$. Yet deleting $v\in L$
isolates $z$. We have $D_0=2$ and $\delta(t)=1=D_0-1$, precisely the
first exceptional value. This example illustrates the distance
argument independently of the group size cutoff.

\paragraph{Counting runs.}
Apply Lemma~\ref{lem:sample} to the $4|B|$ output rows with layer parameter
$b$, using Lemma~\ref{layers}. Sorting by inputs only breaks ties
in the output sample. Now condition on that sample. Regard each
class of equal sampled outputs within each layer as a separate
layer. For $r$ input rows the pattern count including this class
is $O((r+\sigma+b)^3)$ by Lemma~\ref{layers}, since we can append
the $\sigma$ sampled output rows. Within each class the independent
input sample determines the order up to ties. Apply Lemma~\ref{lem:sample}
with layer parameter $b+\sigma$. Concatenation can only merge runs.
The expected counts per group, summed over all layers, are
\[
\begin{aligned}
 \mathbb E\sum_Q J_Q &=
 \Ot\big(|B|(n/\sigma+\sigma^2+b^3)\big)
       =\Ot(|B|n^{4/5}),\\
 \mathbb E I &=
 \Ot\big(m(n/\rho+\rho^2+(b+\sigma)^3)\big)
       =\Ot(mn^{2/3}).
\end{aligned}
\]
Indeed $n/\rho$ and $\rho^2$ are of order $n^{2/3}$, and
$(b+\sigma)^3=O(n^{3/5})$. In particular, no extra factor for the number of layers
multiplies the cost of distinguishing the sampled outputs.

The matrices in this argument are fixed by the graph and the
partition. In particular the targets omitted before sorting are
determined by their true preceding states, independently of both
samples. The algorithm discovers those omissions as it proceeds.
The targets of each layer occur together in one round, so the
analysis does not require access to any future input root.

Summing~\eqref{cost} uses $\sum m=O(n)$, at most $2b+1$ layers
per group and total width at most $n$ per group. The construction
term is
\[
       \Ot(b^{1/2}n^{5/3})
       =\Ot(n^{53/30}),\qquad 53/30<9/5 .
\]
The other terms sum to $\Ot(nb+n^2/b+n^{9/5})$. In particular it
is the sum of the four output counts that fits the budget, even
if their union happens to be much shorter.

\subsection{Completing the accounting}
In a large group, $\sigma$ sampled searches cost $\Ot(nb)$.
The $\rho$ input samples determine a leaf order once, in
$\Ot(m+\rho)$ time. Scanning all targets in all rounds, looking
up the roots, and sorting the layers together cost $\Ot(nb)$. Each
target needs a sampled output key only once. As in Section~\ref{sec:local}, a
comparison of input roots finds the first different leaf in
logarithmic time without reading $\rho$ bits. Converting input
roots to intervals and merged output intervals back to roots is
charged to scans and endpoints. Insert the saved full, empty and
singleton answers by target label. There are $O(n/b^2)$ large
groups. The total scan and sampling cost is $\Ot(n^2/b)$.
Boundary events, small-piece marks and large-piece pointers also
cost $\Ot(n^2/b)$. The predecessor edits of Section~\ref{sec:assemble} cost
$\Ot(n(nb)^{2/3})=\Ot(n^{9/5})$ in expectation.

\paragraph{Why small groups can use the larger cutoff.}
For unit disks the query is a point in the plane, and the input
boundaries are unit circles. In Section~\ref{sec:sparse} use a planar $1/c$-cutting
with $O(c^2\log^2 c)$ cells, for a sufficiently large fixed $c$.
Here are details of the sampling argument. Perturb as in Section~\ref{sec:sparse}
to preserve the finite incidence table. Vertically decompose a
uniform sample without replacement of $s=\lceil Kc\log c\rceil$ circles. Its arrangement
has $O(s^2)$ cells after decomposition. Each open trapezoid has at
most a constant $d$ defining circles (including those defining the
vertical walls). Here $k$ denotes the number of input circles at the node. Given the indices of at most $d$ sample positions,
their circles determine only constantly many candidate trapezoids.
If a candidate has more than $k/c$ conflicts among $k$ circles and
its defining circles miss its interior, the remaining sample avoids
the conflicts with probability at most $e^{-(s-d)/c}$. A union
bound over $O(s^d)$ choices gives failure probability below $1/2$
for large $K$. Stop for $k\le 2s$. Otherwise check all lists and
resample on failure, in expected $O_c(k)$ time. With $c$ fixed large
enough the branching bound is below $c^3/2$. Thus the sum of the
cubic node bounds at depth $i$ is $\Ot(m^3/2^i)$, and the query
points are disjoint at each depth. This gives $\Ot(m^3)$ beyond
the lookup costs.

Here the input disks are used in the ordinary neighborhood
test, without any clipping. Thus the total extra cost over small groups and small pieces is
$\Ot(nb^4)=\Ot(n^{9/5})$. This uses only the cubic trace bound on
ordinary states. Directional rows never enter the state records.

\paragraph{Where the exponent comes from.}
The table collects the expected costs with logarithmic factors
suppressed. The input and output interval bounds include all
large groups, layers and quadrants.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Operation & Bound & Exponent\\
\midrule
Boundary work, marks and large-piece pointers & $n^2/b$ & $9/5$\\
Sampled searches, sorting and scans & $(n/b^2)nb$ & $9/5$\\
State records and edits & $n(nb)^{2/3}$ & $9/5$\\
Small groups and small pieces & $nb^4$ & $9/5$\\
Root lists and visits, excluding input endpoints & $nb+n^2/b$ & $9/5$\\
Directional structures and input endpoints & $\sqrt b\,n^{5/3}$ & $53/30$\\
Reporting and merging the four outputs & $n^{9/5}$ & $9/5$\\
\bottomrule
\end{tabular}
\end{center}
In particular, $b=n^{1/5}$ up to rounding balances the boundary
term $n^2/b$ with the small-group term $nb^4$. The directional
structures now cost less than either term.

\paragraph{Answers and space.}
For each target combine these answers with the boundary and
small-group roots exactly as in Section~\ref{sec:local}. In a large
group the singleton case $q(t)=0$ has already accounted for the
start of the search. The assembled states are therefore the original
shifted balls. Propagate
maxima from missed rounds exactly as in Section~\ref{sec:oracle} to obtain all
eccentricities and take their maximum. The cost is linear in the
construction records and pointers.

For the oracle with $\Ot(n^{9/5})$ space, use the binary state
trees for membership,
taking $O(\log(2n))$ time per test and $O(\log(2n))$ tests per
query, including a possible jump descent. Retain only the state
trees, jump and round information and the vertex and representative
data used by the queries. Their expected size is bounded by the
construction time. To obtain logarithmic query time,
use instead the persistent arrays of Section~\ref{sec:oracle} with fanout
$\lceil n^\delta\rceil$ for a fixed $0<\delta<\varepsilon$.
Each edit costs $O_\delta(n^\delta)$ and membership takes constant
time for fixed $\delta$. The polylogarithmic factors are absorbed
in $n^{\varepsilon-\delta}$. In either case the restart argument in
Section~\ref{sec:oracle} bounds the retained space without changing the order of
the expected preprocessing time. Handle disconnected graphs and
small instances as in Sections~\ref{sec:algorithm} and~\ref{sec:oracle}. This proves Theorem~\ref{thm:unit}.
\hfill$\square$

\section{Online intersection queries for disks with interval colors}\label{sec:rainbow}

Recall the block test in Section~\ref{sec:local}. A position is
covered if at least one disk carrying that position meets the query
disk. We call the positions colors. Each input interval supplies
one disk with a consecutive range of colors. If a disk carries
several intervals, we count one copy per interval. We call each
copy a site.

For $p$ sites and $h$ colors, the weighted construction of
Bae et al.~\cite[Lemma 1 and Appendix A.2.1]{bae} handles arbitrary
subsets of colors in $\Ot(ph^2)$ preprocessing time. We exploit the interval
structure to save almost a factor of $h$.

\begin{theorem}\label{thm:interval}
Let $p,h\ge1$. Each of $p$ closed disks carries a nonempty interval
of colors in $\{1,\ldots,h\}$. For any fixed $\varepsilon>0$ we can
deterministically preprocess them in time and space
\[
             \widetilde O_\varepsilon(p\min\{h,p\}^{1+\varepsilon}).
\]
Given a query disk, we can decide in $O_\varepsilon(\log(2p))$
worst-case time whether it meets a disk of every color. If it
fails, we can report a missing color in the same time. When all
colors occur in the input, we also return a farthest color and
a nearest disk of that color, as defined below.
\end{theorem}

\paragraph{The idea.}
Fix a query center $x$. A site $s$ with center $c_s$ and
radius $r_s$ meets the query disk of radius $R$ precisely when
$f_s(x)=\|x-c_s\|-r_s\le R$. Sort the sites conceptually by
increasing $f_s(x)$, ignoring ties for now.
The first site of each color is its representative. We need the
\emph{last} of these representatives. For instance, suppose the
sites in rank order carry $[1,3]$, $[5,6]$, $[2,5]$ and $[1,6]$,
with $h=6$. The third site is the answer. It is first for color 4,
and every color has appeared by the time we reach it.

Our goal is to partition the plane according to which site is
last. The difficulty is to rule out a proposed site $s$ when a
color it does not carry first appears later in the order. We will
test many proposed sites at once using a single nearest-site diagram.

\paragraph{Candidates and exclusions.}
Let $I_s$ be the interval of site $s$ and let $S_j$ consist of the sites
carrying $j$. If any $S_j$ is empty, all answers are negative.
Otherwise the threshold at $x$ is
\[
 F(x)=\max_{1\le j\le h}\ \min_{s\in S_j} f_s(x).
\]
The query of radius $R$ succeeds precisely when $F(x)\le R$.
A \emph{farthest color} is a color $j$ attaining the maximum.
We return such a $j$ and a site $s$ attaining its minimum. If $F(x)>R$, the query misses color $j$.
For $s\in A$, let $\cell(s,A)$ be the closed region where
$f_s(x)=\min_{t\in A} f_t(x)$. Define
\[
 A_s=\bigcup_{j\in I_s}\cell(s,S_j),\qquad
 B_s=\bigcup_{j\notin I_s}\cell(s,S_j\cup\{s\}).
\]
At points with distinct site values, $F(x)=f_s(x)$ precisely
on $A_s\setminus B_s$.
Indeed, $A_s$ says that $s$ is first for some color. A color
missing from $I_s$ delays completion past $s$ exactly when $s$
beats all its sites. This is the test in $B_s$.

Computing $A_s$ for all sites takes just one nearest-site diagram
per color. The difficulty is $B_s$. Adding each absent site
separately to each color class could require a new diagram for
every such pair. We only need the part of $B_s$ inside $A_s$.

\subsection{Sharing the work among sites}
Fix an integer $d\ge2$. We can assume $h\ge2$ since for one color
a nearest-site diagram suffices. The tree below groups sites for
joint tests and limits the depth of the geometric computations.

The key property we need is that, for each color $j$, its sites
can be read off a single root-to-leaf path. Make an ordered tree
of height at most
$d$ with the colors as leaves and fanout at most
$g=\lceil h^{1/d}\rceil$. Split each range into nearly equal consecutive
parts, using $\min\{g,k\}$ children for a range of $k>1$ colors.
After $i$ splits the largest range has size at most $\lceil h/g^i\rceil$.
The tree has $O(h)$ nodes because no node has just one child.

Store $s$ at a node if its range is contained in $I_s$ but
its parent's range is not. For the root, test only containment.
Write $C_v$ for the list at node $v$. For a fixed $s$, a range
partly covered by $I_s$ must contain
an endpoint of $I_s$. At each depth at most two such ranges
can contribute children to the storage of $s$, each at most $g$.
If $I_s$ contains all colors, store $s$ only at the root. Thus
\[
 L:=\sum_v |C_v|=O(pdg),\qquad
 S_j=\bigcup_{v\text{ on the root-to-}j\text{ path}} C_v .
\]
The lists on any one such path are disjoint. For example, in a binary
tree on eight colors, the interval $[2,6]$ is stored at the three
nodes $[2,2]$, $[3,4]$ and $[5,6]$. Exactly one of these nodes is
on the path to color 4, and none is on the path to color 7.

\paragraph{Fix one nonempty list $C=C_u$.}
For every $s\in C$ let $D_s=\cell(s,C)$. Within $D_s$ we
already know that $s$ beats every other member of $C$ away from
ties. We can therefore test it against another list without
removing those other members. For each node $v$,
construct just one additively weighted nearest-site diagram, on
$C\cup C_v$. It gives all the cells
\[
 H_{s,v}=\cell(s,C\cup C_v),\qquad s\in C.
\]
Repeated occurrences of the same site in this union are identified.
An empty $C_v$ gives $H_{s,v}=D_s$. At a point of $D_s$,
membership in $H_{s,v}$ tests whether $s$ is at least as close
as every site in $C_v$.

For $s\in C$ we seek a color outside $I_s$ for which $s$ beats
all the sites on its path. At an internal node it must beat the
current list and succeed in at least one child. This gives the
following computation from the leaves upward.
\[
 T_{s,v}=
 \begin{cases}
 \varnothing & v\text{ is leaf }j\in I_s,\\
 H_{s,v} & v\text{ is leaf }j\notin I_s,\\
 H_{s,v}\cap\displaystyle\bigcup_{w\text{ child of }v}T_{s,w}
     & v\text{ is internal}.
 \end{cases}
\]
At the root this gives exactly $D_s\cap B_s$. To see this, distribute
the intersections over the unions. Every retained leaf $j$ contributes
the intersection of all $H_{s,v}$ along its path. That intersection
is $\cell(s,C\cup S_j)$, which equals
$D_s\cap\cell(s,S_j\cup\{s\})$ for $j\notin I_s$.
The leaf test uses the full interval of $s$, even when only part
of it was stored at $u$.

\paragraph{Why these restrictions suffice.}
Repeat for every nonempty $C_u$. For each $s$ take the union of its
root answers, denoted by $B'_s$. Clearly $B'_s\subseteq B_s$.
Suppose $x\in A_s\cap B_s$. Choose a color $j$ for which $s$ is nearest. Exactly
one list on the path to $j$ contains $s$. That list is a subset of
$S_j$, so $x$ lies in $D_s$ for this list.
The corresponding root answer $D_s\cap B_s$ therefore contains
$x$. Thus $B_s$ and $B'_s$ agree throughout $A_s$, and
\[
                  A_s\setminus B'_s=A_s\setminus B_s .
\]

\subsection{Geometry and construction cost}
For $k$ disks the additively weighted nearest-site diagram has
complexity $O(k)$ and can be built in $O(k\log(2k))$ time
\cite[Lemma 7]{das}. We build one such diagram on $C_u\cup C_v$
for each ordered pair $(u,v)$ with $C_u\ne\varnothing$.
The total input size is bounded by
\[
 \sum_{u,v} (|C_u|+|C_v|)=2\,(\text{number of nodes})\,L=O(hL).
\]
Here the sum includes even the skipped pairs. We enumerate only
nonempty first lists and traverse the tree once per such list.
The bound also covers the $O(h)$ visits per stored occurrence of a site, including
empty cells. To get $A_s$ for every site, build the $h$ diagrams on
$S_j$ separately, at total input size at most $ph$.

\paragraph{A formula for a cell on a ray.}
Consider the ray $c_s+\tau u$ for a unit vector $u$ and $\tau\ge0$.
We want one coordinate for the extent of the cell in direction
$u$. Taking the reciprocal of the distance makes the boundary
formula particularly simple. A competitor $t$ imposes the inequality
$\|\tau u-v\|\ge \tau+\delta$, where $v=c_t-c_s$ and
$\delta=r_t-r_s$. Assume for now that centers are distinct and
$|\delta|\ne\|v\|$.
If $\delta>\|v\|$ the cell is empty. If $\delta<-\|v\|$ the
competitor imposes no restriction. In the remaining case, for
$\tau>0$ the inequality is equivalent to
\[
 \frac{1}{\tau}\ \ge\
 \max\left\{0,\frac{2(\langle u,v\rangle+\delta)}
                         {\|v\|^2-\delta^2}\right\}.
\]
Indeed, squaring when $\tau+\delta\ge0$ cancels $\tau^2$ and
leaves $2\tau(\langle u,v\rangle+\delta)\le\|v\|^2-\delta^2$. If $\tau+\delta<0$,
the original inequality holds automatically and
$\|\tau u-v\|\ge\|v\|-\tau>-\delta-\tau$, so the squared inequality
also holds.

Every nonempty cell of $s$ thus contains its center and meets each
ray in an initial interval. Represent it by the \emph{reciprocal}
of the outer radius, using zero for an unbounded ray and $+\infty$
for an empty cell. The formula shows that a finite positive piece is
affine in the two coordinates of $u$. Two distinct such functions
agree in at most two directions, since a line meets the unit circle
in at most two points.

\paragraph{Obtaining the pieces.}
Read the arcs of each cell from its diagram. An arc against $t$
projects to a single angular interval, split at a fixed cut if
necessary, since a ray has at most one finite tie with $t$.
Sort the intervals and fill uncovered directions with zero, using
limiting directions at infinity. Handle empty cells and the whole
plane explicitly. A cell with $k$ boundary arcs contributes $O(1+k)$
pieces. In particular, we do not scan all competitors for each cell.

\paragraph{Combining the cells.}
On each ray, a union keeps the longer initial interval and an
intersection keeps the shorter one. For reciprocal radii these
operations become minimum and maximum, respectively. Merge overlapping pieces with identical
formulas before computing an envelope. For $K$ interval pieces the
order-four Davenport--Schinzel bound gives near-linear envelope size
\cite{ds}. Indeed, an alternation $ababab$ would put its four
middle occurrences in the common domain of the two pieces, forcing
at least three changes of order. We compute the envelope on open angular intervals, merging
adjacent intervals with the same answer. Isolated ties need no
separate pieces because we perturb the query center below.
Divide and conquer computes the envelope in $\Ot(K)$ time by merging
two sorted envelopes in linear time using their common angular
refinement. A binary intersection uses the same scan.

At a node we first take the envelope over its children, then
intersect with the cell for that node. Each child contributes to
just one such envelope. A level with
input size $K$ therefore costs and produces at most
$O(K\log^{O(1)}(2K))$. There are at most $d$ levels, followed by
one final union per site for each of $A_s,B'_s$. The depth is fixed,
so all descriptions together cost $\widetilde O_d(hL+ph)$. This is where
using a tree of constant depth matters.

\subsection{Locating the last representative}

The region $A_s\setminus B'_s$ need not be connected. Its intersection
with any ray from $c_s$ is especially simple. Subtracting one initial
interval from another leaves at most one interval.

For example, put three equal-radius sites on a line. In order
from left to right their coordinates are $0,4,12$ and their
colors are red, blue, red. Take $s$ at $0$ and look to the right.
The site $s$ is nearest among the red sites up to $6$.
The blue site is closer than $s$ precisely beyond $2$.
Thus $s$ determines $F$ on $(2,6)$. The endpoints are ties.
\begin{center}
\begin{tikzpicture}[x=.86cm,y=.56cm,font=\small]
\draw[->,gray] (-.5,0)--(13,0);
\draw[sea,line width=2pt] (2,0)--(6,0);
\foreach \x in {2,6}{
\draw[sea,thick,fill=white] (\x,0) circle(2.4pt);
\node[below] at (\x,-.1) {$\x$};}
\foreach \x in {0,12}{
\fill[rust] (\x,0) circle(3pt);
\node[below] at (\x,-.1) {$\x$};}
\fill[blue!75!black] (4,0) circle(3pt);
\node[below] at (4,-.1) {$4$};
\node[above] at (0,.07) {$s$};
\node[above,sea] at (4,.07) {$F(x)=f_s(x)$};
\end{tikzpicture}
\end{center}

\paragraph{From radial descriptions to pieces.}
Write $a(u),b(u)$ for the reciprocal radii of $A_s,B'_s$.
The region with positive radial width occurs where $a(u)<b(u)$,
and there its open radial interval is
\[
                  1/b(u)<\tau<1/a(u).
\]
Here $1/\infty=0$ and $1/0=\infty$. Scan the two angular lists
together. On each common interval, split wherever the two formulas agree
at an isolated direction. There are at most two such directions. Identical formulas contribute nothing. Each surviving piece is bounded by
at most two rays and two bisector arcs, allowing missing or degenerate
boundaries. Use two angular charts or split into quadrants so the
angular intervals can be processed by algebraic comparisons.

Pieces for the same site have disjoint interiors by construction.
If pieces for two distinct sites had overlapping interiors, that
open overlap would contain a point off all bisectors. At that point
two distinct site values would both equal $F(x)$, a contradiction.
This argument applies to the \emph{winning} pieces only. Overlaying
the individual cells or the exclusion regions would have no such
guarantee.

\paragraph{Retaining a witness.}
On a ray from $c_s$, label the surviving interval by a color $j$
whose cell in the union defining $A_s$ extends farthest along
the ray. That cell contains the entire surviving interval. Thus
$s$ is nearest for $j$ there. Since no missing color delays
completion, this $j$ attains the maximum in $F(x)$.

To handle coincident formulas on the envelope for $A_s$, group
the input arcs by formula. Within each group sweep their angular
endpoints and retain one active color on each resulting interval.
The formula can stay unchanged when the color realizing it changes.
Refine the final envelope at those endpoints, including for the
zero formula on unbounded rays. This adds at most one cut per input arc endpoint. The resulting pieces carry labels $(j,s)$ and
cover every point away from ties, site centers and auxiliary cuts.

\paragraph{A fixed search domain.}
We do not know the query centers in advance, so we must handle
unbounded pieces. Map the entire plane into a fixed square by
\[
 (x_1,x_2)\longmapsto(\phi(x_1),\phi(x_2)),\qquad
 \phi(t)=t/(1+|t|).
\]
This homeomorphism onto $(-1,1)^2$ has a rational inverse
on each half axis. Splitting at the axes therefore preserves constant
algebraic complexity, including for unbounded pieces. Use the map
only for point location. All distances refer to the original plane.

Vertically decompose each image separately inside the square, using
its closure to include limiting endpoints at the square boundary.
For example, a section unbounded below now has lower endpoint $-1$.
Each resulting open cell has a nonempty vertical interval
$(l(x),u(x))$ over an open horizontal interval. The two functions
are continuous there. Each original piece gives only constantly many
cells.

\subsection{Saving the sweep for future queries}
Sweep from left to right, saving a version of the search tree
at each event. The horizontal coordinates where cells start or
end, together with $-1$ and $1$, divide the square into vertical
slabs. Within each slab, order the active cells by their lower
endpoints. Two such endpoints cannot coincide because the open
vertical intervals would overlap. By continuity their order cannot
change while both cells are active.

The root saved for a slab must contain exactly the cells active
throughout its interior, in the order valid at every abscissa there.
At each event delete ending cells using the order on the left,
then insert starting cells using the order on the right. Compare
boundaries at a sample abscissa in the appropriate slab. Use a
balanced tree with path copying and save one root per slab.
For $K$ cells there are $2K$ updates, each taking $O(\log(2K))$
time and new nodes.

\paragraph{Query.}
Binary search for the slab. In its tree, evaluate the lower
boundaries at the query abscissa to find the highest one below
the point. The perturbation below puts the point inside a cell.
Its bottom must be the boundary found, since any other interval
starting between them would overlap it. Read $(j,s)$ from this
cell. Both searches together take $O(\log(2K))$ time.

\paragraph{Ties and tangencies.}
Following the limiting argument of Gudmundsson and Wong~\cite[Appendix F]{gw},
perturb the sites symbolically and evaluate the final test on the
original input. Use independent infinitesimals for coordinates and
radii, with positive increments for radii. Use one perturbation per
record throughout. At query time perturb both coordinates of the
query center by fresh independent infinitesimals smaller than all
site scales, before applying $\phi$. This avoids ties, event lines,
axes and cuts, even at a site center. No query affects a stored root.

Fix any real query center $x$. For the returned pair $(j,s)$, the
perturbed sites and query center satisfy
\[
       f'_s(x')=\min_{t\in S_j} f'_t(x')=
                      \max_i\min_{t\in S_i}f'_t(x').
\]
For this fixed query, sufficiently small successive perturbations
realize all symbolic comparisons. Send them to zero, smallest first.
By continuity of distances and finite minima and maxima, the equality
persists for the original data. Test $f_s(x)\le R$ on these data,
so tangencies count. The argument applies separately to each query,
even one chosen adaptively. No single numerical perturbation
has to work for all future queries.

\paragraph{Time and space.}
Each envelope selects among existing supports. A new angular
endpoint is inherited or comes from comparing two original
supports. The coordinate map and vertical decomposition add only
constantly many algebraic steps. Thus each predicate uses constantly
many labels and its symbolic sign can be evaluated in constant time
as in Section~\ref{sec:sparse}.

Choose $d=\max\{2,\lceil1/\varepsilon\rceil\}$. There are
$L=O(pd\lceil h^{1/d}\rceil)$ stored occurrences. Constructing
the $K$ cells costs $\widetilde O_d(hL+ph)=
\widetilde O_\varepsilon(ph^{1+\varepsilon})$ in time and space,
which also bounds $K$. Persistence adds $O(K\log(2K))$ time and space.

\paragraph{Why the query bound depends only on $p$.}
Before building the tree, compress the colors. For $I_s=[a_s,b_s]$,
sort all $a_s,b_s+1$ together with $1,h+1$. Between consecutive
distinct entries $u<v$ all colors in $[u,v-1]$ have identical site
sets. Keep $u$ to represent them. A sweep counting active intervals
detects any uncovered class, in which case we always report its
representative. This takes $O(p\log(2p))$ time. Otherwise every
site still carries an interval in the new order. Apply the construction
with at most $\min\{h,2p+1\}$ colors, retaining the original
representatives. This gives the stated preprocessing bound and
$O_\varepsilon(\log(2p))$ query time, proving
Theorem~\ref{thm:interval}.\hfill$\square$

\section{Proof of the trace bound for Jordan regions}\label{sec:pseudo}
We return to Theorem~\ref{thm:pseudo}, used in
Section~\ref{sec:unit} for disks and their clipped parts. Recall
that whenever two regions intersect without containment, at least
one of their two differences must be path connected.

For disks, a crossing between two paths drawn through disk centers
lets us exchange their ends at a cost of at most one extra edge.
For Jordan regions we draw each part of the path inside its own
region. Opposed edges may now cross. We will correct the vertical
ray counts of Section~\ref{sec:parity} so that the same parity
identity still holds.

\paragraph{Why this includes pseudo-disks.}
For pseudo-disks, the boundaries of any two geometrically distinct
regions meet in at most two points. Let $D,E$ intersect with
neither containing the other. The set $D\setminus E$ is path connected in this case. If the
interiors are disjoint, we have removed at most two boundary points
from $D$. Otherwise $\partial E$ has points in both the interior
and the exterior of $D$. For the first assertion join a common interior point to a
point of $\operatorname{int}D\setminus E$ inside $\operatorname{int}D$.
For the second, if $\partial E$ were contained in $D$, so would $E$
be, since every point outside $D$ has a path to infinity avoiding $D$.
Thus $\partial E$ must meet $\partial D$ at least twice, and by
hypothesis it meets it exactly twice. The two resulting open subarcs
lie on opposite sides of $\partial D$. The inner one is a crosscut,
which separates the interior of $D$ into two domains by the Jordan
curve theorem. Exactly one is outside $E$. Any point of
$\partial D\setminus E$ can be joined to that domain in a small
neighborhood avoiding $E$, by the Jordan--Sch\"onflies theorem.

\medskip
\noindent\begin{minipage}[c]{.63\linewidth}
\raggedright\textbf{One difference can be disconnected.}\par
Take $D=[0,4]^2$ and let $E$ be the closed triangle with vertices
$(0,2),(5,1),(5,3)$. Their boundaries meet at the three marked
points. The horizontal segment $[0,4]\times\{2\}$ lies in $E$
and separates the two shaded parts of $D\setminus E$.
Yet $E\setminus D=E\cap\{x>4\}$ is convex. This pair satisfies
the hypothesis of Theorem~\ref{thm:pseudo}.
\end{minipage}\hfill
\begin{minipage}[c]{.35\linewidth}\centering
\begin{tikzpicture}[scale=.83]
\fill[sea!18] (0,2)--(0,4)--(4,4)--(4,2.8)--cycle;
\fill[sea!18] (0,2)--(0,0)--(4,0)--(4,1.2)--cycle;
\fill[rust!30] (4,1.2)--(5,1)--(5,3)--(4,2.8)--cycle;
\draw[sea,thick] (0,0) rectangle (4,4);
\draw[rust,thick] (0,2)--(5,1)--(5,3)--cycle;
\draw[dashed] (0,2)--(4,2);
\foreach \x/\y in {0/2,4/1.2,4/2.8} \fill (\x,\y) circle (2pt);
\node[sea] at (2,3.4) {$D\setminus E$};
\node[sea] at (2,.6) {$D\setminus E$};
\node[rust,above] at (4.83,3.06) {$E$};
\end{tikzpicture}
\end{minipage}\par\medskip

Section~\ref{sec:unit} uses this theorem for a family containing
both disks and clipped disks. The algorithmic bounds themselves
are for Euclidean disks. The trace bound alone does not provide
the geometric operations needed for arbitrary Jordan regions.

\subsection{What the counting argument needs}
Recall the incidence graph of Section~\ref{sec:trace}, with a vertex
for each row $x\in\F$, a vertex for each site index $i$ and an edge
$xi$ whenever $i\in x$. Recall that $e=xi$ and $f=yj$ are opposed if
\[
                  i\in x\setminus y,\qquad j\in y\setminus x.
\]
For disks, Lemma~\ref{drawing} made opposed edges disjoint. In the
drawing below, two opposed edges may cross an odd number of times.
Nevertheless, it suffices to find bits $\mu_e(z)$ for every edge
$e$ and nonincident vertex $z$ such that for all opposed pairs
\begin{equation}\label{eq:goal}
  \crs(e,f)=\mu_e(y)+\mu_e(j)+\mu_f(x)+\mu_f(i)
  \qquad\text{in }\parity.
\end{equation}
Indeed, in~\eqref{eq:par1} replace each upward ray count $U_e(z)$
by $U_e(z)+\mu_e(z)$. The four corrections add up to the crossing
parity, so we recover the identity for disjoint edges. The difficulty is that the same correction must work in many
equations. For example, $\mu_e(j)$ must work for \emph{every}
opposed edge ending at $j$, even though those edges may follow
entirely different paths.

For pseudo-disks, two arcs in general position, one in each region,
cross evenly if the ends of each lie outside the other
region~\cite{bpr,cgl}. We will obtain the parity statement we need under the weaker
hypothesis of Theorem~\ref{thm:pseudo}. First we locate
the endpoints that can violate the exterior condition. Next we
extend the arcs to move those endpoints outside whenever possible.
Finally we show that the crossings introduced by these extensions
give consistent corrections.

\subsection{Where two paths can meet}
Choose one witness $(v_x,k_x)$ for each row. The \emph{host} $H(z)$
of an incidence vertex $z$ is the region of $v_x$ for $z=x$ and the
region of $a_i$ for $z=i$. Choose distinct representative points
in the interiors of the hosts, even for vertices with the same host.
For each incidence edge $e=xi$, choose a shortest path from $v_x$ to
$a_i$. Write its regions in order as $D_0,\ldots,D_p$.
Throughout this proof regions on a path carry their graph labels.
A shortest path has no repeated label. Choose a joint in $D_{h-1}\cap D_h$ for every step. Join successive
joints inside the intervening region, using the representative points
at the two ends. This gives one arc $\alpha_{e,D}$ per region $D$
on the path. A path of length zero has one arc in a single region.
The joints are internal to the drawing of an edge. We call the two representatives at its ends the
\emph{outer endpoints}. The paths at this stage are continuous.
We count crossings only after the common polygonal approximation
in Lemma~\ref{extend}.

\begin{lemma}\label{align}
Let $D_0,\ldots,D_p$ and $E_0,\ldots,E_q$ be the paths of opposed
edges $xi,yj$. They share no graph vertex. If $D_h\cap E_l\ne
\varnothing$, then $h-l=k_x-k_y$. Thus each region on one path meets
at most one region on the other, and every joint of either path lies
outside every region of the other.
\end{lemma}
\begin{proof}
The exclusions and the two incidences give
\[
 d(v_x,a_j)+d(v_y,a_i)\ge k_x+w_j+1+k_y+w_i+1\ge p+q+2.
\]
A common graph vertex would allow us to exchange suffixes at no
extra cost. For intersecting regions the edge between them gives
\[
 k_x+w_j+1\le d(v_x,a_j)\le h+1+q-l\le h+1+k_y+w_j-l.
\]
Hence $h-l\ge k_x-k_y$. Interchanging the paths proves the reverse
inequality. Finally, a joint in an opposite region would make that
region meet two consecutive regions of the first path.
\end{proof}

\subsection{Moving the outer endpoints}
By Lemma~\ref{align}, every joint already lies outside the
opposite regions. Only the first and last points of a path might
still lie inside one of them. We will move an endpoint
away from the opposite region by attaching a walk to it.
The choice of this walk is important. If two incidence edges end
at site $i$ and face the same opposite region, we must use the
same extension at $i$ for both. Otherwise the cancellation in
Section~\ref{sec:four} could fail.

Fix a total order on the region labels. For each ordered pair of
intersecting regions $D,E$ with distinct labels choose an
\emph{anchor} $b_{D,E}$ in $\operatorname{int}D\setminus E$ if
$D\not\subseteq E$. Such a point exists since $E$ is closed and
$D$ is the closure of its interior. If $D\subseteq E$, choose the
anchor anywhere in $\operatorname{int}D$. All anchors can be chosen
distinct from one another and from the representatives and joints.

For every incidence vertex $z$ hosted by $D$ choose a path $\gamma(z,E)$
in $D$ from its representative to $b_{D,E}$. Make this choice once,
regardless of which edge at $z$ is being drawn.

\paragraph{Extending a single pair of arcs.}
Consider a meeting pair $D,E$ on the paths of opposed edges $e,f$.
Write $\alpha=\alpha_{e,D}$ and $\beta=\alpha_{f,E}$. At each outer endpoint $z$ of
$\alpha$ attach the path $\gamma(z,E)$ to the anchor in $D$.
Denote the collection of attached paths by $L$. Similarly, let $M$
consist of the paths $\gamma(z,D)$ attached to $\beta$. We write
the extended walks as $\alpha+L$ and $\beta+M$. The joints stay
fixed. Crossing counts add modulo two, with multiplicity.

A joint already lies outside the opposite region, so it needs
no extension. This leaves three possibilities.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Position of $D$ & Ends of $\alpha$ & What we attach\\
\midrule
Internal & Two joints & Nothing\\
End of a nontrivial path & One joint, one representative & One path\\
Only region on the path & Two representatives & Two paths to $b_{D,E}$\\
\bottomrule
\end{tabular}
\end{center}
In the last case the extensions meet at the anchor, so the walk
is closed. In the other cases we may need a return path to close
it for the parity argument. That return path is never included in
the crossing corrections.

\begin{lemma}\label{extend}
The walks and auxiliary paths can be drawn as polygonal walks in
general position, with the following two properties simultaneously.
Arcs assigned to disjoint regions are disjoint. For every opposed
pair and every pair of meeting regions along their paths,
\[
  \crs\big(\alpha+L,\,\beta+M\big)=0.
\]
\end{lemma}

\begin{proof}
We will close both extended walks without adding any crossings
between them. Two closed polygonal walks in general position cross evenly by
Section~\ref{sec:parity}. We first choose continuous return paths
and then explain how to make all walks polygonal simultaneously.

\paragraph{Neither region contains the other.}
By Lemma~\ref{align}, the joints of either walk lie outside the
opposite region. The anchors also lie outside the opposite region.
Interchange the walks if necessary so that $D\setminus E$ is path
connected. This choice is local to the proof and does not change
the fixed order of the region labels.

If the extended walk in $D$ is open, close it by a path in
$D\setminus E$. The resulting closed walk lies in $D$, and its
return path misses the extended walk in $E$. Now close the latter
walk, if open, by a path in $\mathbb R^2\setminus D$. Such a path
exists because the exterior of a closed Jordan region is path
connected. This second return path may leave $E$. It misses the
\emph{entire} first closed walk, including its return path.
This is why path connectivity of just one difference suffices.

\paragraph{Containment.}
Suppose $D\subseteq E$. A joint of the arc in $D$ would belong to
$E$, contradicting Lemma~\ref{align}. Thus the path on this side
has length zero and the two extensions already close the walk in
$D$. If $D\ne E$, the other walk is closed or has both endpoints
outside $D$. In the latter case close it in $\mathbb R^2\setminus D$
as above. If $D=E$ as sets, both walks are already closed.
The case $E\subseteq D$ is symmetric.

\paragraph{A common polygonal approximation.}
There are finitely many paths, including the auxiliary return paths
just chosen. Each return path and the part of the opposite walk it
must avoid are disjoint compact sets, as are arcs assigned to
disjoint regions. Approximate all paths uniformly by polygonal walks
and perturb them into general position, keeping the total displacement
below one tenth of the smallest required positive separation, if any.

Preserve prescribed connections. Use a single polygonal copy of
each arc $\alpha_{e,D}$ and each extension $\gamma(z,E)$ throughout.
Give distinct paths separate interior subdivision vertices, even
when their original images coincide. Unrelated joints that happen
to coincide may be separated. These drawings need not remain inside
the original regions. The required separations persist, including
when consecutive regions are tangent. All crossings between the two
closed walks therefore occur between the extended walks themselves.
Their number is even, as claimed.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.4cm,y=1.4cm,font=\small]
\draw[sea!65] (0,0) circle[radius=1.6];
\draw[rust!65] (2,0) circle[radius=1.6];
\node[sea] at (-.8,1.04) {$D$};
\node[rust] at (2.8,1.04) {$E$};
\draw[sea,very thick] (-1.12,0)--(1.35,0);
\draw[rust,very thick] (2.45,.55)--(.95,.55)--(.95,-.55);
\draw[sea,thick,dashed] (1.35,0)--(1.35,-.75)--(-.95,-.96);
\draw[rust,thick,dashed] (.95,-.55)--(2.4,-.55);
\fill[sea] (-1.12,0) circle(1.4pt) node[above] {joint};
\fill[rust] (2.45,.55) circle(1.4pt) node[right] {joint};
\fill[sea] (1.35,0) circle(1.6pt) node[right] {$i$};
\fill[rust] (.95,-.55) circle(1.6pt) node[left] {$j$};
\fill[sea] (-.95,-.96) circle(1.5pt) node[right,yshift=-5pt] {$b_{D,E}$};
\fill[rust] (2.4,-.55) circle(1.5pt) node[right] {$b_{E,D}$};
\node[sea] at (-.05,.19) {$\alpha$};
\node[rust] at (1.85,.75) {$\beta$};
\node[sea] at (.05,-.67) {$L$};
\node[rust] at (1.88,-.36) {$M$};
\end{tikzpicture}
\caption{The two solid arcs cross once. Both site endpoints lie in
the overlap. Extending them by the dashed paths gives two crossings
in total. Here the second crossing is between the extensions themselves,
so omitting it or counting it twice would give the wrong parity.}
\label{fig:anchors}\end{figure}

\subsection{One system of corrections for all opposed pairs}
In Figure~\ref{fig:anchors} the solid arcs cross once, and so do
the two dashed extensions. Which edge should account for the
second crossing? Counting it on both sides would cancel it in
$\parity$. We assign it to the edge whose region comes first in
the fixed order. The choice of which walk we closed in the parity
proof plays no role here.

\begin{lemma}\label{separate}
The polygonal drawing of the incidence edges admits a single
assignment of bits satisfying~\eqref{eq:goal}.
\end{lemma}
\begin{proof}
Consider again the meeting regions $D,E$ on $e,f$. Use $L,M$ as above. By Lemma~\ref{extend},
\[
 0=\crs(\alpha+L,\beta+M).
\]
If $D<E$, expanding and regrouping gives
\[
 \crs(\alpha,\beta)=
 \underbrace{\crs(\alpha+L,M)}_{\text{charged to }e}
 +\underbrace{\crs(\beta,L)}_{\text{charged to }f}.
\]
If $E<D$, exchange the roles. The first term includes
$\crs(L,M)$ and the second does not. Crucially, the charge to $e$ depends on $f$ only
through the extensions in $M$, one for each outer endpoint of
$\beta$. We can therefore assign the charge separately to those
endpoints. The same argument applies to the charge to $f$.

\paragraph{Computing the charge from one endpoint.}
Fix $e$ and a nonincident vertex $z$ with host $E=H(z)$.
We must compute $\mu_e(z)$ without knowing which edge at $z$ will
play the role of $f$. For each region $D$ on the path of $e$ that
meets $E$ and has a different label, do the following.
\begin{enumerate}
\item Take the arc of $e$ in $D$. If $D<E$, attach its extensions
to $b_{D,E}$. Otherwise keep the arc as it is.
\item Count its crossings with the single path $\gamma(z,D)$.
\end{enumerate}
Let $\mu_e(z)$ be the parity of the total count. The choices in
both steps depend only on $e$ and $z$. The fixed label order assigns
each crossing of two extensions exactly once, even if different
region pairs use different sides to close their walks first. In particular, we never
inspect the arc taken by an edge leaving $z$.

To verify the rule, take $f=yj$. In a meeting pair $D,E$, the paths
in $M$ come precisely from the endpoints of $f$ hosted by $E$.
Adding their contributions gives $\crs(\alpha+L,M)$ if $D<E$
and $\crs(\alpha,M)$ otherwise, exactly the charge to $e$.
Each endpoint host occurs once on the shortest path of $f$.
If that path has length zero, both endpoints contribute at the same
position. Summing over all meeting pairs thus gives
$\mu_e(y)+\mu_e(j)$.
The charges to $f$ likewise sum to $\mu_f(x)+\mu_f(i)$. By
Lemma~\ref{extend}, disjoint regions contribute no crossings. This
accounts for every crossing of the original two incidence edges.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pseudo}]
Choose axes so that distinct vertices in the polygonal drawing
have distinct horizontal coordinates. Order the sites from left
to right by their representatives. For each incidence edge $e$
and nonincident vertex $z$, set
$\widehat\lambda_e(z)=U_e(z)+\mu_e(z)$.
For opposed edges $xi,yj$, Lemma~\ref{separate} and~\eqref{eq:par1}
give
\[
 \widehat\lambda_{xi}(j)+\widehat\lambda_{yj}(i)
 =\widehat\lambda_{xi}(y)+\widehat\lambda_{yj}(x)
     +[x<y]+[x<j]+[i<y]+[i<j].
\]
The same sum over complementary pairs as in Section~\ref{sec:four}
gives~\eqref{eq:par2} with these corrected bits. Each bit is fixed
independently of the quadruple, so Theorem~\ref{thm:rows} applies.
The unit disk construction in Section~\ref{sec:clique}
gives the matching lower bound.
\end{proof}

\section{Concluding remarks}
The two algorithms use the same bound on the number of traces.
The improvement for unit disks comes from the last step of a
shortest path. Once we split the source disks into four parts,
the geometric test in each direction costs less, and the bound
for Jordan regions controls the total number of intervals before
we merge the four answers.

\paragraph{Can arbitrary radii match the unit disk bound?}
With $b$ of order $n^{1/5}$, processing $\Ot(n^{5/3})$ input
intervals within $\Ot(n^{9/5})$ time would allow about $b^{2/3}$
work per interval. The unit disk algorithm needs only about
$\sqrt b$. For arbitrary radii the query radius varies as well
as the center. Can we use the interval structure of the color
sets to achieve the required saving? At this choice of $b$,
the small-group structure of Section~\ref{sec:sparse} would also
need a cubic bound up to logarithmic factors to avoid an
$n^\varepsilon$ loss.

\paragraph{Can we go below $n^{9/5}$ for unit disks?}
A faster interval test alone would leave the costs of boundary
searches, state records and small groups unchanged. In particular,
the terms $n^2/b$ and $nb^4$ already balance at $b=n^{1/5}$.
An improvement along these lines would require a different way
of handling at least one of these two costs.

\end{document}